\documentclass[11pt,a4paper]{article}

\usepackage[margin=30mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{links}{RGB}{20,70,111}
\usepackage[colorlinks,allcolors=links,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Tournament Isomorphism in Time n\string^O(log log n)},
            pdfauthor={Daniel Neuen}}
\usepackage[capitalise,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{inputresult}[theorem]{Input}
\crefname{inputresult}{Input}{Inputs}
\Crefname{inputresult}{Input}{Inputs}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf{1}}
\newcommand{\calA}{\mathcal A}
\newcommand{\calB}{\mathcal B}
\newcommand{\calC}{\mathcal C}
\newcommand{\calT}{\mathcal T}
\newcommand{\op}{\mathrm{op}}
\newcommand{\fro}{\mathrm{F}}
\newcommand{\trans}{\mathsf T}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Iso}{Iso}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\nolinkurl{#1}}}
\newcommand{\DGMN}{Dbouk, Germany, Mouawad and Najem}
\newcommand{\cost}[1]{2^{O(#1\log(#1+2))}}
\setlist{itemsep=2pt,topsep=4pt}
\title{Tournament Isomorphism in Time $n^{O(\log\log n)}$}
\author{Daniel Neuen\\TU Dresden}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic algorithm that solves the isomorphism problem for $n$-vertex tournaments in time $n^{O(\log\log n)}$.
\end{abstract}

\section{Introduction}

A tournament orients each pair of distinct vertices in exactly one
direction. An isomorphism is a bijection of the vertices preserving all
these directions. The automorphism group of a tournament has odd order
and is therefore solvable by the Feit--Thompson theorem~\cite{FT63}.
Given a partition and a solvable group controlling the movement of
its parts, one can efficiently combine isomorphisms of the induced
subtournaments. The problem is to obtain enough information about
the movement of the parts without making too many guesses.

Babai and Luks~\cite[Theorem~4.1]{BL83} gave an $n^{O(\log n)}$-time
algorithm for tournament isomorphism. We improve this bound for
arbitrary tournaments while computing the full set of isomorphisms.

\begin{theorem}\label{thm:main}
There is a deterministic $n^{O(\log\log n)}$-time algorithm that,
given two $n$-vertex tournaments, either reports that they are
nonisomorphic or returns an isomorphism between them and generators
of the automorphism group of the first tournament.
\end{theorem}

\paragraph{Relation to strongly regular graph isomorphism.}
In a recent preprint, \DGMN{} (DGMN)~\cite{DGMN} propose an
$n^{O(\log\log n)}$-time algorithm for strongly regular graph isomorphism.
A \emph{strongly regular graph} is a regular simple undirected graph
with both edges and nonedges in which the number of common neighbors
of two distinct vertices depends only on whether they are adjacent.

The proof of \cref{thm:main} draws on two parts of the DGMN algorithm.
First, we adapt their local search to functions constructed from the
tournament. We use their method of squaring a list of functions
when the relevant fourth products are small, and their construction
of arithmetic from dependencies when a large product occurs.
The search gives either a set of intermediate size or a large set
partitioned into small classes labeled by sets of vectors.
Second, when the search returns such a partition, we use the DGMN
linear-group algorithm to find all linear maps that simultaneously
match the labels and preserve a tournament on the classes.
\Cref{sec:inputs} specifies the results used from version~1 of their
preprint. We use their Propositions~3.30 and~5.3 directly. For the
large fourth products we derive the form we need from their
Lemmas~5.7--5.9, following their Sections~4.18 and~5.5--5.6.
In particular, we do not need a reduction of tournaments to strongly
regular graphs.

\paragraph{Related work.}
Ponomarenko gave polynomial-time isomorphism tests for cyclic
tournaments~\cite{Pon92} and for Schurian tournaments~\cite{Pon13}.
In the first case there is an automorphism that is a single cycle
on all vertices. In the second, the stable colors of ordered pairs
defined in \cref{sec:prelim} are exactly the orbits of the
automorphism group on ordered pairs. Our use of stable colors
requires no such orbit information.

A useful way to exploit solvability is to grow a partial isomorphism
along a sparse spanning graph. Arvind, Ponomarenko and
Ryabov~\cite{APR25} studied arc-colored tournaments in which the union
of the colors of maximum out-degree at most $k$ is strongly connected.
Here one can reach every vertex from every other by a directed path
using these colors. They gave an algorithm of running time
$f(k)n^{O(1)}$ for a function $f$ of $k$ alone.
Grohe and Neuen~\cite{GN26} obtained such a bound with $k$ the twin-width.
For tournaments this is the least $k$ for which one can merge parts
pairwise, from singletons to the whole vertex set, so that each part
at each stage has at most $k$ other parts with arcs in both directions
between the two parts. Their method finds suitable sparse relations by
refining colors of pairs. Our algorithm for a sparse relation follows
this approach.

Ra{\ss}mann and Schweitzer~\cite{RS26} gave polynomial-time algorithms
for bounded VC dimension and for a bounded number of transitive color
classes. The VC (Vapnik--Chervonenkis) dimension is the largest size
of a set on which the out-neighborhoods realize all subsets by
intersection. In a transitive color class all arcs point forward in
some linear order.
Neuen~\cite{N26} obtained a running time $f(|V(F)|)n^{O(1)}$ for
tournaments excluding a given tournament $F$ as an induced
subtournament. In particular every proper hereditary class, that is,
a proper isomorphism-closed class closed under taking induced
subtournaments, admits a polynomial-time test. The uniformity of
\cref{thm:main} matters here, as no fixed tournament is excluded from
the inputs.

For general graphs, Babai~\cite{Babai16} proved a quasipolynomial
time bound $2^{(\log n)^{O(1)}}$. Recent preprints of Chen and
Li~\cite{CL26} and Hajiaghayi and JafariRaviz~\cite{HJ26} give
$2^{o((\log n)^2)}$ bounds, the latter with exponent
$O((\log n)^2/(\log\log n)^{1/6})$. These results also apply to
tournaments. For each vertex $x$, take a path $L_x P_x R_x$, add
the undirected edge $L_x R_y$ for each arc $x\to y$, and attach one,
two and three leaves to $L_x,P_x,R_x$, respectively. All nonleaves
have degree at least two. The numbers of adjacent leaves identify
the three roles, and the neighbors of $P_x$ recover the two copies
of $x$. Thus isomorphisms of the resulting graphs on $9n$ vertices
induce tournament isomorphisms, and every tournament isomorphism
lifts. Restricting the returned automorphisms to the middle vertices
also gives the full induced group.

\paragraph{The reduction.}
Refining colors of ordered pairs gives a partition of the unordered
pairs into graphs called constituents. The difficult case is when
there is one vertex color and every constituent is connected and
has large degree. Let $k$ be their minimum degree. Fix any nonempty
proper subset $W$ of vertices and group the remaining vertices by
their lists of pair colors towards $W$. We prove that some nonempty
class has size at most
\[
                         \frac{6n^2}{k|W|}.
\]
The bound holds for every $W$, including sets chosen using previous
comparisons. It follows from a rank estimate for a submatrix of the
skew polar factor, combined with the shortest-path argument of Chen
and Li~\cite[Appendix~D.3]{CL26}. If we already have a coset of maps
on $W$, we can add \emph{all} sufficiently small classes together.
Their lists of colors determine their motion under any map on $W$.
This avoids guessing an image at each successive extension.

It remains to compare one set $W$ of size at least $n^\delta$ for a
constant $\delta>0$. We obtain it from products of entries of a
rational approximation to the same polar factor. The products define
a family of functions indexed by the vertices. If their fourth
moments are small on suitable quadruples, we construct a set of
intermediate size by repeatedly squaring the number of approximately
orthogonal functions. Otherwise the construction of DGMN gives either
such a set or a large set partitioned into small classes, each labeled
by a set of vectors. One linear map must transport all the labels.
We encode a tournament on the classes in the linear comparison.
The resulting action on classes is solvable, so we can combine it
with the internal isomorphisms of the classes.

\Cref{sec:prelim,sec:inputs} give the notation and the external
results. \Cref{sec:pieces,sec:polar} handle the recursive comparisons
and the extension from $W$. \Cref{sec:search,sec:large} construct the
sets and labels, and \cref{sec:algorithm} finishes the algorithm and
its analysis. \Cref{sec:squaring,sec:extraction} give the quantitative
arguments for small and large fourth products, respectively.

\paragraph{AI statement.}
The results are obtained using ChatGPT 6.3 Astra. ChatGPT also produced the current write-up with essentially no input by the author.
The goal of this preliminary version is to disseminate the main result and its proof in the current initial form.

\section{Preliminaries}\label{sec:prelim}

All sets under consideration are finite. All logarithms have base two.
Exponents chosen as constant algorithmic thresholds are rational.
We measure running time in bit operations. Constants in asymptotic
bounds are absolute unless a dependence is specified. We handle bounded
input sizes by exhaustive search, so estimates involving powers of $n$
may assume that $n$ is sufficiently large.

\subsection{Tournaments, maps and groups}

Write $T=(V,\to)$ for an irreflexive binary relation on $V$ such that
exactly one of $x\to y$ and $y\to x$ holds for any distinct $x,y$.
Its order is $n=|V|$, its arcs are the pairs $(x,y)$ with $x\to y$,
and $T[W]$ is its restriction to $W\subseteq V$. The out-neighborhood
of $x$ is $\{y:x\to y\}$, and its size is the out-degree. A tournament
is regular if its out-degrees are equal. We use primes for corresponding
objects on the second input.

Let $\Sym(V)$ denote the group of all permutations of $V$.
We compose maps right to left, so $fg(x)=f(g(x))$. We write $G\le H$
for a subgroup and $\langle S\rangle$ for the group generated by a
set $S$ of permutations. An action of $G$ on a set $X$ is a
homomorphism $G\to\Sym(X)$. Its kernel consists of the elements
acting trivially, and the action is faithful if its kernel is trivial.
Write $\Iso(T,T')$ for the set of isomorphisms from $T$ to $T'$ and
$\Aut(T)=\Iso(T,T)$. A \emph{coset of maps} from $V$ to $V'$ is a set
$fG=\{fg:g\in G\}$, where $f:V\to V'$ is a bijection and
$G\le\Sym(V)$. We specify it by $f$ and generators of $G$, and allow
the empty answer separately. If $f\in\Iso(T,T')$, then
$\Iso(T,T')=f\Aut(T)$. A \emph{transporter} is the set of allowed
maps carrying one specified object to another. Within a coset it is
empty or a coset of the subgroup preserving the source object.
Computing a comparison means computing this entire transporter.
We use standard polynomial-time permutation group algorithms for
membership and for reducing generator lists to polynomial size
\cite{Seress03}. For an action given on generators, applying the action
to these generators gives generators of the image.

A group $G$ is \emph{solvable} if repeated replacement of the group by
the subgroup generated by its commutators $g^{-1}h^{-1}gh$ eventually
gives the identity group. Subgroups, images and finite direct products
of solvable groups are solvable. If a homomorphism has solvable image
and solvable kernel, its domain is solvable as well, since some term
of the commutator series lies in the kernel.
No tournament automorphism interchanges two vertices, as this would
reverse their arc. In particular there is no nonidentity involution.
Pairing the nonidentity elements with their inverses shows that
$|\Aut(T)|$ is odd. Hence $\Aut(T)$ is solvable~\cite{FT63}.

\begin{theorem}[Restricted isomorphism
{\cite[Theorems~2.5 and 2.6]{GN26}, \cite{BL83,Miller83}}]
\label{thm:solvable}
Given a coset $fG$ with $G$ solvable, one can compute in polynomial
time the maps in the coset that are isomorphisms of two given arc-colored
directed graphs, or of two given hypergraphs. A hypergraph on a set
$X$ is a family of subsets of $X$, listed explicitly. Its isomorphisms
carry the family on one side onto the family on the other.
\end{theorem}

We may impose several relations successively, since each step returns
a subgroup on the source. A binary relation can be represented by
coloring the ordered pairs according to membership. Unary colors can
also be imposed, for instance by encoding each color class as a
hyperedge with its own extra point fixed by the group. When applying
a test on a derived domain we can retain the original points as a
separate copy with their original action. This keeps track of the
actual maps witnessing the test.

\subsection{Stable pair colors}

We use the two-dimensional Weisfeiler--Leman algorithm
($2$-WL)~\cite{WL68}.
Initially color $(x,y)$ by equality or, for distinct vertices, by
the direction of their arc. In each round replace the current color
$\chi(x,y)$ by its combination with the multiset
\[
             \big\{\!\big\{(\chi(x,z),\chi(z,y)):z\in V\big\}\!\big\}.
\]
Run the two refinements jointly, using the same names for equal data
on both sides and ranging over $z$ in the respective tournament.
One can sort the data to assign common integer names. Stop when the
partition of the disjoint union of the two sets of ordered pairs no
longer changes. This takes polynomial time since every strict refinement
increases the number of parts. We reject if the color multiplicities
differ. Every isomorphism preserves all these colors by induction on
the rounds. Below, $\chi$ denotes the stable coloring, with color set
$\calC$. The \emph{vertex color} of $x$ is $\chi(x,x)$.

We recall the matrix description of the stable coloring in terms
of coherent algebras~\cite{Higman87}. Write $I$ for the identity
matrix, $J$ for the all-ones matrix and
$\one$ for the all-ones column vector, in each case on the indicated
index set. For $c\in\calC$ let $A_c$ be the zero-one matrix of the
ordered pairs of color $c$. The real linear span $\calA$ of the $A_c$
consists of the matrices constant on each color. It contains $I,J$,
and is closed under entrywise products. Transposition takes $A_c$ to
$A_{c^*}$ for a color $c^*$, since the color of a reversed pair
is determined by the original color at every round. Stability makes
$(A_c A_d)_{xy}$ depend only on $\chi(x,y)$, because this entry counts
the occurrences of $(c,d)$ in the displayed multiset. Thus $\calA$ is
also closed under matrix multiplication.

Call the coloring \emph{homogeneous} if it has just one vertex color.
Then all matrices in $\calA$ have constant diagonal. In particular the
diagonals of $A_c A_c^\trans$ and $A_c^\trans A_c$ show that the row
and column sums of $A_c$ are constant, and counting entries shows the
two constants are equal. Consequently $T$ is regular of out-degree
$(n-1)/2$ and $n$ is odd. For each off-diagonal color $c$, the color
$c^*$ is distinct from $c$ because the coloring remembers orientation.
The undirected graph with adjacency matrix $A_c+A_{c^*}$ is a
\emph{constituent}. We count it once for the pair $\{c,c^*\}$.
The coloring is \emph{primitive} if it is homogeneous and all its
constituents are connected. When $n>1$ and the coloring is homogeneous
write $k$ for the minimum of the constituent degrees. All of these
definitions concern the stable coloring, without a transitivity
assumption on $\Aut(T)$.

\subsection{Linear algebra and transport}

For a real matrix $A$ write $A^\trans$ for its transpose,
$\|A\|_{\op}$ for its largest singular value,
$\|A\|_{\fro}^2=\sum_{i,j}A_{ij}^2$ for the squared Frobenius norm
and $\|A\|_{\max}=\max_{i,j}|A_{ij}|$. The rank is denoted by $\rk A$
and the trace of a square matrix by $\tr A$. For index sets $X,Y$
write $A[X,Y]$ for the corresponding submatrix. A matrix is doubly
stochastic if its entries are nonnegative and all row and column sums
are one. We use $\one_U$ for the zero-one indicator of a set $U$.
Expectations $\E$ are with respect to the specified finite probability
law. In particular, the Gram matrix of a random column vector $P$ of
functions is $\E PP^\trans$, the matrix of their pairwise inner products.

A construction on a set $X$ is \emph{transported} by a bijection
$\varphi:X\to X'$ if relabeling its input by $\varphi$ relabels the
output in the indicated way. For example, for a matrix this means
$A'_{\varphi(x)\varphi(y)}=A_{xy}$. For functions $g_i$ on outcomes
in $X^2$ it means
$g'_{\varphi(i)}(\varphi(x),\varphi(y))=g_i(x,y)$.
A \emph{trial} specifies corresponding auxiliary data on the two
inputs. It \emph{covers} a map if the map transports the data, with
any further correspondence required by the trial. A family of trials
covers a set of maps if each map is covered by at least one trial.
In particular, one may choose a tuple on the source in any way and
try all its images on the target. Subsequent transported computations
with these parameters then cover every isomorphism.

\section{Inputs from the strongly regular graph algorithm}\label{sec:inputs}

We first state a consequence of the construction of DGMN that
produces an arithmetic table. We then state the two results we
invoke directly, one for reducing the doubling ratio of the table
and one for comparing strings under a linear group. All references
to numbered results of DGMN are to~\cite{DGMN}.

\subsection{The large fourth-product construction}

Let $X$ have size $m$, put $u=\log m$, and let $s\ge 6$ be a fixed
integer. For each $P\subseteq X$ of size at most $s$ a \emph{row}
$D(P)$ is a subset of $X$. Write $Px=P\cup\{x\}$. We require, whenever
the rows in question are defined,
\begin{align*}
 &P\subseteq D(P),\qquad P\subseteq Q\ \Longrightarrow\ D(P)\subseteq D(Q),\\
 &x\in D(P)\ \Longrightarrow\ D(Px)=D(P),\\
 &y\in D(Px)\setminus D(P)\ \Longrightarrow\ x\in D(Py).
\end{align*}
These are the closure and exchange axioms within the arities in use.
We call the size of the parameter set of a row its arity.
The table is \emph{simple} if $D(\varnothing)=\varnothing$ and
$D(\{x\})=\{x\}$ for every $x$.

Here are the rank conventions. For $Y\subseteq X$ with $|Y|\le s$,
the operation $P\mapsto D(P)\cap Y$ on subsets of $Y$ gives a
matroid closure, that
is, an extensive, monotone, idempotent operation satisfying exchange.
Idempotence follows by adjoining the elements of a row one at a time.
A list is independent if each entry lies outside the row of its
predecessors. The rank $r(P)$ is the maximum length of an independent
sublist of distinct members of $P$. For unions we abbreviate the rank
of the union by $r(P,Q,\ldots)$, ignoring repetitions. A circuit is a
minimal dependent set.

For clarity, the following consequences use only the displayed axioms.
One can interchange adjacent entries of an independent list, by
monotonicity and exchange. Scanning a list and retaining each entry
outside the row so far gives an independent list with the same final
row. Such a list is a basis. Indeed, given a spanning list and an
independent list, replace elements of the former successively by the
entries of the latter. For a new entry $y$ put the already inserted
entries first. At the first position $x$ where $y$ enters the row,
exchange allows $x$ to be replaced by $y$ without changing the final
row. Thus the independent list is no longer than the spanning list.
In particular adjoining $y$ preserves rank exactly when $y$ belongs to
the row. Also, extending a basis of $P\cap Q$ first to one of $P$ and
separately to one of $Q$ gives spanning lists whose union spans
$P\cup Q$. Hence
\[
           r(P\cup Q)+r(P\cap Q)\le r(P)+r(Q).
\]
We use these facts only for lists whose combined supports fit the
arity bound. The rank of a set agrees in all such restrictions.

A \emph{test} takes a tuple of at most $s$ parameters from $X$ and
returns a subset of $X$. It may use the current rows and the given
function data. Its parameter set $P$ consists of the distinct entries
of the tuple. We allow ordered positions and repetitions. The algorithm
in \cref{sec:search} adds entries to rows until a pass makes no change.
We call such a table stable. For a fixed $\kappa>0$ the condition
required of a test at a stable table is
\begin{equation}\label{eq:supply}
     S\not\subseteq D(P) \quad\Longrightarrow\quad |S|\ge m^{1-\kappa}
\end{equation}
for every returned set $S$. The parameters themselves need not be
independent. If the test explicitly requires its output $x$ to lie
outside $D(P)$, a single witness therefore guarantees at least
$m^{1-\kappa}$ choices of $x$. This implication concerns the
distinct outputs, even if a test uses further existential variables.

Let $g_i$ for $i\in X$ be rational functions on $X^2$ with the uniform
law. Put
\[
                  M_{ij,kl}=\E g_i g_j g_k g_l .
\]
Thus $M$ is indexed by ordered pairs and is positive semidefinite,
being the Gram matrix of the $g_i g_j$. Its entries are unchanged
under any permutation of the four positions. For a pair $I=(i,j)$
we also use $I$ for its set of entries in expressions for rank.

We describe the numerical condition on this matrix used in the
construction. Fix $B_0=1000$. At exponent $b>0$, consider a rank-three
quadruple of weight $M_{I,K}>m^{-b}$. For a pairing $I,K$ of its
positions, a \emph{common pair} is an ordered pair $J$ satisfying
\[
 \begin{split}
   M_{I,J},M_{K,J}&>m^{-B_0 b},\\
   r(I,J)=r(K,J)&=3,\qquad r(I,J,K)=4 .
 \end{split}
\]
The quadruple is \emph{good at $b$} if there are at least
$m^{1-B_0b}$ common pairs for each of the three pairings. It is
\emph{saturated at $b$} if it is good at $b$ and for each pairing
there is a common pair $J$ for which both $(I,J)$ and $(K,J)$ are
good at $B_0b$.

For a prime $p$, let $\F_p$ be the field of integers modulo $p$.
An \emph{arithmetic table of radius $R$} over $\F_p$
has a finite alphabet $A$ of distinct elements, called letters, with
zero and scalar multiplication by $\F_p$. It records equality of sums
of up to $R$ letters, including the empty sum. The alphabet is closed
under scalars. More precisely, the recorded equality is an equivalence
relation on words of length at most $R$, restricting to ordinary
equality on letters. It respects permutations of summands, insertion
or deletion of zero, substitution of equivalent subwords and
cancellation of a common summand. Scalar multiplication acts termwise
on words and respects equality. The usual scalar identities hold on
letters, including $0x=0$, $1x=x$, $a(bx)=(ab)x$ and
$ax+bx=(a+b)x$. All these rules concern expressions within the radius.
In a \emph{signed table} we require only zero, negation and addition.
Negation acts termwise and preserves equality, with $x+(-x)=0$ and
$-(-x)=x$ in place of the scalar identities. Thus
$A-A$ denotes the set of distinct differences in the table. More
generally $U\pm V=\{x\pm y:x\in U,\ y\in V\}$, and $jU$ denotes
the sums of $j$ elements of $U$. These conventions concern short
expressions only. A table need not come with a realization in a
vector space. If the table has a nonzero letter $x$ and radius at
least two, its $p$ scalar multiples are distinct. Indeed $ax=bx$
would imply $(a-b)x=0$, and for $a\ne b$ scaling by $(a-b)^{-1}$
would give $x=0$. Hence $p\le |A|$ in every use below.
An \emph{occurrence} $(i,x)$ assigns the letter $x$,
called an address, to the index $i$. We count occurrences with
multiplicity. A transport of tables preserves zero, scalars and all
the indicated equalities, and acts on occurrences together with the
map on indices.

\begin{proposition}[Extraction from large fourth products]\label[proposition]{in:high}
Let $m$ be sufficiently large in terms of the constants below.
Fix a radius $R$, a sufficiently small accuracy $\eta>0$ and a
constant $0<\rho<10^{-3}$. For sufficiently small fixed $\beta>0$
with $3B_0^2\beta<\rho$, and then sufficiently small fixed
$\kappa>0$, the following holds for a constant arity bound $s$ and a
fixed finite family of transported polynomial-time tests as above.
The cap and the test formats can be fixed before choosing $\kappa$.
The tests can
be evaluated on provisional rows, using the empty set for undefined
data. Assume that the functions have polynomial bit length and satisfy
\begin{equation}\label{eq:momentinput}
 \E g_i^2=1,\quad |g_i|\le m^{4\kappa},\quad
 0\le \E g_i g_j\le m^{-0.01}\quad(i\ne j),\qquad M_{ij,kl}\ge0 .
\end{equation}
Let the table of rows be simple, obey the closure and exchange
axioms, have $|D(P)|\le m^\kappa$, and satisfy \eqref{eq:supply} for
the tests. Suppose also that
\begin{enumerate}[label=\textup{(\roman*)}]
\item whenever $M_{ij,kl}>m^{-\rho}$, each position belongs to the
row of the other three,
\item at least $m^{3-3\kappa}$ ordered rank-three circuits have
weight greater than $m^{-\beta}$, and
\item among ordered rank-three quadruples of weight greater than
$m^{-3\beta}$ at most $m^{3-2900\beta}$ fail to be saturated at $3\beta$.
\end{enumerate}
Given two such instances, one can list corresponding objects in
deterministic polynomial time, with polynomially many trials. On
the source each object is either a subset of $X$ of size in
$[m^c,m^{1-c}]$ for a constant $c>0$ depending only on the fixed
parameters, or a prime-field arithmetic
table of radius $R$ with occurrences such that
\begin{equation}\label{eq:occ}
 \begin{split}
 |A|&\le m^{1+\eta},\qquad K(A)\coloneqq\log(|A-A|/|A|)\le\eta u,\\
 \#\text{occurrences}&\ge m^{1-\eta},\qquad
 \#\text{occurrences at any index or letter}\le m^\eta .
 \end{split}
\end{equation}
The same bounds hold on the target. Every bijection transporting the
functions and rows is covered by a trial in which it maps the specified
subsets to one another or extends to a transport of the tables and
occurrences.
\end{proposition}

We prove \cref{in:high} in \cref{sec:extraction}, including the
specification of the tests. This is the part of the proof of
\cite[Section~4.18 and Proposition~5.10]{DGMN} leading to their
display~(40). Our prefix is empty and every original index has its
own point. The functions denoted by $a_i$ in their Section~5.5 are
our $g_i$. Thus we use $M$ itself in testing common pairs, with no
further squaring. In \cref{sec:search,sec:large} we verify the
hypotheses for the functions obtained from a tournament.

The next input reduces the doubling ratio while restoring the radius
of the table after each step. DGMN~\cite[Sections~1.3 and 5.3]{DGMN}
bound the sizes of short sumsets by the minimum-growth argument of
Petridis~\cite[Proposition~2.1]{Petridis12}. To reduce the ratio they
use the entropy method of Gowers, Green, Manners and Tao~\cite{GGMT25}.
In particular, the proof of \cite[Lemma~5.4]{DGMN} adapts the shear
and projection argument of Correia~\cite{Correia26}. Chen and
Li~\cite[Section~6]{CLQ26} also use this argument for sums of bounded
length.

\begin{inputresult}[Reduction of the doubling ratio,
{\cite[Proposition~5.3]{DGMN}}]\label[inputresult]{in:doubling}
Put $\theta=10^{-5}$. There are absolute constants $K_*>0,C_2,C_3$
and a fixed radius $R$ with the following property.
Let a table of this radius over $\F_p$ satisfy
\[
          m^{1-2\theta}\le |A|\le m^{1+\theta/2},
          \qquad K=K(A)\le\eta u
\]
for sufficiently small $\eta>0$.
The following constructions take polynomial time in $m$ and commute
with transport, up to the choice of a vector space basis.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $K\le K_*$ or $\log p>4K$, specifying an origin in $A$
gives distinct vector labels for its letters in a space over $\F_p$
of log size at most $\log |A|+C_3K$. Transports respecting the origin
act by linear isomorphisms.
\item Otherwise one obtains a scalar-closed set $B$ of short sums
containing zero. With $C=B-B$ and $Y=10C$ one has
\[
         |B|/|A-B|\ge 2^{-C_2 K},\qquad
         |Y|,\ |Y-C|\le |A|2^{C_2 K}.
\]
The output includes either a nonempty list of sets $E\subseteq Y$
of size in $[m^{0.01},m^{0.99}]$, or a surjection $\psi:C\to A'$
onto the alphabet of a new table of the same radius and field,
with fibers of size at most $m^{0.01}$ and $K(A')\le0.03K$.
In this case $\psi(b-b')=\psi(b)-\psi(b')$ for $b,b'\in B$.
There are no parameters to match in constructing the new table.
\end{enumerate}
\end{inputresult}

The radius here is uniform over repeated applications. In the proof
of \cite[Proposition~5.3]{DGMN} the word length $\ell$ for $B$ is
fixed first. Literal sums through $22\ell$ letters are available,
since $Y-C\subseteq 22\ell A$ using $A=-A$ and $0\in A$.
In \cref{lem:addresses} one can test $x-z=b$ by comparing $z$
with $x-b$ and $b+w=y$ by comparing $w$ with $y-b$. These require
only the lists $A-B$ and $Y-C$ with their equality tests. The
construction of the new table in \cite[Lemma~5.6]{DGMN} restores
the full radius on its new letters. We never expand a word through
several successive tables. The constants in \cref{in:doubling} can
thus be fixed before choosing the accuracy in \cref{in:high}.

\subsection{Comparison under a linear group}

Write $\GL(e,p)$ for the group of invertible linear maps on the space
$F=\F_p^e$. A string on $F$ is a function from $F$ to a finite
alphabet. A map $h\in\GL(e,p)$ takes $z$ to the string $z\circ h^{-1}$.
A tag is additional data on a string that must agree literally.

\begin{inputresult}[Linear comparisons,
{\cite[Sections~3.1--3.2 and Proposition~3.30]{DGMN}}]\label[inputresult]{in:linear}
Let $d\ge 1$, $e\log p=O(d)$, and use the natural action of
$\GL(e,p)$ on $F$. For explicitly given data of total length $2^{O(d)}$,
the following computations take deterministic time $\cost{d}$ and
return the full coset in the given group.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In a \emph{named comparison}, find the maps carrying one given
string on $F$ to another.
\item In an \emph{occupied comparison}, the objects present on each
side are listed with positive multiplicities. Given all single-object
transporters within and between the two lists, find the maps carrying
one multiset onto the other. The transporters are the complete sets
of maps for the given action, including the self-comparisons.
\end{enumerate}
\end{inputresult}

This uses only the first source of groups in DGMN, with one linear
factor of natural width $\log|F|=e\log p$, acting faithfully.
The map from the permutation representation to the matrix group
is obtained by reading the images of a basis. Its inverse is given
by evaluating the matrix on all vectors. There is no extra kernel
and we supply no affine comparison. The bound is the full bound
of their Proposition~3.30, including its recursive calls for sparse
sets of vectors. This distinction matters even for $p=2$, since
$|\GL(e,2)|=\prod_{j=0}^{e-1}(2^e-2^j)$ can be $2^{\Theta(d^2)}$.

We record the scope of this invocation. Proposition~3.30 of DGMN
uses their Theorem~2.1 on permutation group quotients
\cite[Corollary~24.12]{YCL26}, the group algorithms and structural
results collected in their Lemmas~5.12 and~7.9, and the algorithm
of Chen and Li for intersecting matrix cosets
\cite[Corollary~9.13]{CLQ26}. In particular we rely on the part of
their proof that combines comparisons of individual objects into
a simultaneous comparison. The reduction to individual transporters
in the next proof only supplies the input for that algorithm.

\begin{corollary}\label[corollary]{cor:strings}
Let $F=\F_p^e$ with $e\log p=O(d)$. One can compare unordered lists
of distinct tagged strings on $F$ over a four-symbol alphabet under
$\GL(e,p)$ in $\cost{d}$ time if the list sizes and tag lengths are
$2^{O(d)}$.
\end{corollary}
\begin{proof}
For $e=0$ the group is trivial. Otherwise we may list all elementary
row additions, coordinate interchanges and nonzero coordinate
scalings as permutations of $F$. They generate $\GL(e,p)$ by
elimination and their description takes $2^{O(d)}$ time.
Identify both spaces with $F$ in their given bases. For every ordered
pair of objects $i,j$ from the union of the two lists, put $T_{ij}$
equal to the empty set for unequal tags and otherwise use the named
comparison of \cref{in:linear}. Then $h\in T_{ij}$ exactly when $h$
carries object $i$ to object $j$. Consequently $1\in T_{ii}$,
$T_{ji}=T_{ij}^{-1}$ and $T_{jk}T_{ij}\subseteq T_{ik}$ for all
$i,j,k$, also when the lists overlap.
Reduce each nonempty answer to a representative and a generator
list of length polynomial in $|F|$ before assembling the next input.
One occupied comparison with multiplicities one now suffices. There
are $2^{O(d)}$ calls in all. At no stage do we list strings absent
from both inputs.
\end{proof}

\section{Comparing tournaments in pieces}\label{sec:pieces}

In this section a recursive call on two sets means a comparison of the
ordinary tournaments induced on these sets. It returns the full
isomorphism coset. We can subsequently impose any required colors by
\cref{thm:solvable}. In particular the colors used by a parent call
need not be recoverable from the induced tournaments.

\subsection{Lifting the action on the parts}

The lifting argument is the one used by Ra{\ss}mann and
Schweitzer~\cite[Lemma~4.6]{RS26} to combine isomorphisms of parts
under a prescribed solvable action. We keep track also of the action
on previously compared vertices.

Let $\calB,\calB'$ be partitions of two vertex sets. The \emph{type}
of a part $B$ is the isomorphism class of $T[B]$. When all pairwise
comparisons between parts on both sides are available, we can give
equal types equal integer names by taking the equivalence classes of
nonempty comparisons. We include comparisons of a part with itself.

\begin{lemma}\label[lemma]{lem:lift}
Suppose we are given the internal comparisons of all parts and a
coset with solvable group on $\calB$ specifying the allowed bijections
$\calB\to\calB'$. In polynomial additional time we can compute all
isomorphisms inducing an allowed bijection. The same holds if the
coset also acts on a separate set of old points, whose prescribed
motion must be retained.
\end{lemma}
\begin{proof}
Restrict the coset to respect types by \cref{thm:solvable}. Reject
if the result is empty. Choose a representative tournament $T_\tau$
for each type $\tau$ and fix isomorphisms
$\iota_B:T[B]\to T_\tau$ for all parts of that type, on both sides.
Lift an allowed map $\pi$ on the parts by using
$\iota_{\pi(B)}^{-1}\iota_B$ on $B$ and the given map on the old
points. Do this for a coset representative and, on the source, for
each group generator. The identifications cancel under composition.
Adjoin generators of $\Aut(T[B])$ supported independently on each
source part. Any map inducing $\pi$ and preserving the internal
tournaments differs from its chosen lift by exactly such independent
automorphisms. The projection to the joint action on the old points
and the parts has their direct product as kernel and a solvable image.
The lifted group is therefore solvable. At this stage the tournaments
inside the parts are the only required relations on the new points.
Impose all remaining arcs and any prescribed relations by
\cref{thm:solvable}. This last step works for arbitrary binary
relations on the enlarged domain, even if the arcs between parts
do not form a tournament.
\end{proof}

For \emph{named parts}, where each part has a fixed corresponding
part, just take the direct product of the matching internal cosets
and impose all arcs. Only one recursive call per part is required.

To handle initially unrestricted movement, form an auxiliary tournament
on the parts. Grohe and Neuen~\cite[proof of Claim~4.2]{GN26}
orient a pair of parts by the majority of the arcs between two
compatibly chosen orbits of odd size. See also the discussion of
quotient tournaments in~\cite[Section~2]{RS26}. Here we can use the
isomorphism type of the entire pair of parts.
For distinct parts $B,C$, put
\[
           \tau(B,C)=[T[B\cup C],B,C]_{\cong},
\]
the isomorphism type with both parts distinguished in that order.
Compare two such structures by taking the product of the two matching
internal cosets and testing the cross-arcs. Here and below cross-arcs
are arcs between different parts. Thus we can number these types
jointly on both sides in polynomial additional time. No canonical
choice of the numbering is necessary.

\begin{lemma}\label[lemma]{lem:quotient}
Orient $B$ towards $C$ if the number of $\tau(B,C)$ is smaller than
that of $\tau(C,B)$. This gives a tournament on $\calB$, called the
quotient tournament. Every isomorphism carrying the partition onto
the target partition induces an isomorphism of the two quotient
tournaments.
\end{lemma}
\begin{proof}
Equality of the two types would give an automorphism of $T[B\cup C]$
interchanging $B$ and $C$ as sets. Its action on the two parts would
have order two, impossible for an element of a group of odd order.
Thus exactly one direction is chosen. A partition-preserving
isomorphism preserves both ordered types, and hence their comparison.
\end{proof}

A partition is \emph{nontrivial} if it has at least two parts and some
part has at least two elements. We use a pair of partitions when all
isomorphisms must carry one to the other. We reject unequal multisets
of part sizes. If the sizes vary, the unions of parts of each given
size are named parts. For $b$ equal parts of size $n/b$, compare all
parts within and between the inputs. This takes at most
$2\binom{b+1}{2}+b^2\le3b^2$ recursive calls, using inverses for
reversed comparisons. Compare the quotient tournaments by one call
of order $b$. Their isomorphism coset has solvable group, so
\cref{lem:lift} finishes the comparison. By \cref{lem:quotient} these
operations retain all isomorphisms. We only need the equal-part
procedure when $2\le b\le n/2$.

\subsection{Growing along a sparse relation}

The strategy of extending a group action one layer at a time goes
back to Luks~\cite[Section~2.1]{Luks82}. For tournaments, the key
step of comparing overlapping neighbor sets on disjoint copies
appears in the auxiliary algorithm of Arvind, Ponomarenko and
Ryabov~\cite[Proposition~3.1]{APR25} and in the proof of Lemma~4.1
of Grohe and Neuen~\cite{GN26}. We give the version for an undirected
relation, using recursive tournament comparisons on the neighbor sets.

\begin{lemma}\label[lemma]{lem:sparse}
Given corresponding connected undirected graphs on the two vertex
sets, of maximum degree at most $k$, we can compute all tournament
isomorphisms respecting these graphs with polynomial additional work
and polynomially many recursive calls of order at most $k$.
\end{lemma}
\begin{proof}
Fix a source root and try all target roots. Partition the two graphs
into layers by distance from their roots. Incompatible layer sizes
eliminate the trial. Write $L_j$ for layer $j$ and
$W_j=\bigcup_{i\le j}L_i$. Starting with the unique map of the roots,
maintain all maps on $W_j$ preserving the layers, the induced graph
and the tournament.

For each $v\in L_j$, let $B_v$ be the set of its graph neighbors
in $L_{j+1}$. These sets cover the next layer. Color $v$ by $|B_v|$
and impose this color on the coset. Form disjoint copies
$\{v\}\times B_v$ of all nonempty sets, with the internal tournament
inherited from $B_v$. Compute the internal comparisons by recursion.
A map on $W_j$ determines the map on copy indices by its action on
$v$. Append this action to the representative and generators, retaining
the action on $W_j$. Use the lifting step of \cref{lem:lift} to
preserve the internal tournaments of the copies.

On the resulting domain let $q$ fix $W_j$ and send $(v,x)$ to $x$.
Impose the equivalence relation $q(a)=q(b)$ and the two relations
obtained by pulling the graph and tournament back along $q$. Thus
there is an arc from $a$ to $b$ precisely if $q(a)\to q(b)$.
In particular there is no arc in either direction between two
copies of the same vertex. These three binary relations can all be
imposed by \cref{thm:solvable}. The surviving maps induce maps on the equivalence
classes, identified with $W_{j+1}$. Apply this operation to the
representative and generators. Every such induced map preserves the
required data. Conversely any desired map $f$ of the larger ball
restricts to an allowed map on $W_j$ and lifts to the copies by
$(v,x)\mapsto(f(v),f(x))$. This proves the induction. There are at
most $n$ layers per root trial, the copied domains have polynomial
size, and $|B_v|\le k$. The final root trials are combined as in
\cref{lem:merge} below.
\end{proof}

\subsection{Comparing classes labeled by sets of vectors}

Here we use the quotient tournament a second way. As in
\cite[Section~4.19]{DGMN}, a single linear map must transport the
sets of vectors naming the classes. The group of linear maps preserving
this family of sets can induce a nonsolvable action on the classes.
We therefore encode the quotient arcs in the linear comparison itself,
using ordered pairs of names.

\begin{lemma}\label[lemma]{lem:names}
Suppose $W,W'$ are partitioned into classes
of size at most $q$, with distinct names $N_B\subseteq F=\F_p^e$ on
each side, and $|W|,|W'|,p^e\le n^{O(1)}$. In $n^{O(\log\log n)}$
additional time and polynomially many recursive calls of order at
most $q$ we can compute all tournament isomorphisms $f:W\to W'$
carrying classes to classes and satisfying
\[
              hN_B=N'_{f(B)}\quad\text{for all }B
              \quad\text{for some }h\in\GL(e,p).
\]
\end{lemma}
\begin{proof}
Compare the internal tournaments of the classes by recursion and
construct their quotient tournaments. For each ordered pair of
classes, including repetitions, use the four-symbol string
\[
        z_{B,C}(v)=\bigl(\one_{N_B}(v),\one_{N_C}(v)\bigr),
                        \qquad v\in F .
\]
Tag the string by the ordered pair of internal types and a symbol for
the quotient direction or for equality. All strings on one side are
distinct since the names are distinct. Compare the lists by
\cref{cor:strings} with $d=\lceil\log n\rceil$.

The diagonal strings force a bijection of the names. This determines
a unique bijection of the classes, and then each remaining string
has a unique required image. Its tag forces the correct quotient arc.
Conversely a linear map matching the names, types and quotient arcs
carries the whole list to the target. Project a successful coset to
the classes by computing these permutations for its representative
and generators. Indeed, if the representative is $h_0$ and its
source group is $G$, the class bijections obtained are exactly the
one induced by $h_0$ composed with the image of $G$. This image is
solvable since it preserves the quotient tournament, regardless of
the kernel of the action of $G$ on the classes. Apply
\cref{lem:lift}. Every desired map passes the quotient test by
\cref{lem:quotient}, and every returned map admits a single linear
witness for the entire family.
\end{proof}

We record the rule for combining successful trials
from~\cite[equation~(2)]{DGMN}.

\begin{lemma}\label[lemma]{lem:merge}
Let $\calT$ be the desired transporter, either empty or a coset of
maps. Suppose each successful trial returns a coset $f_iG_i\subseteq
\calT$ and each map in $\calT$ belongs to some returned coset.
If any trial succeeds, then for any successful representative $f$,
\[
                 \calT=f\langle G_i,\ f^{-1}f_i:
                                      i\text{ successful}\rangle .
\]
If none succeeds then $\calT$ is empty.
\end{lemma}
\begin{proof}
Write $\calT=fG$ in the nonempty case. For each $i$, we have
$f^{-1}f_i\in G$ and $f^{-1}f_i G_i\subseteq G$, whence $G_i\le G$.
Conversely the displayed coset contains every $f_iG_i$, proving
equality by coverage.
\end{proof}

\section{The polar factor and extension across a cut}\label{sec:polar}

The use of pair colors to capture spectral information has precedents
in the work of F{\"u}rer~\cite{Furer10} and Rattan and
Seppelt~\cite{RSe23} on graphs. For tournaments,
Neuen~\cite[Lemma~3.6]{N26} uses the coherent algebra to recover
distances between projections onto one eigenspace. Here we use
all nonzero singular values of the skew adjacency matrix to form
one matrix whose restriction to any cut has operator norm at most one.

Throughout this section the stable coloring is homogeneous and $n>1$.
Let $S$ be the skew adjacency matrix, with $S_{xx}=0$ and $S_{xy}=1$
if $x\to y$, $S_{xy}=-1$ if $y\to x$. Put $\Pi=I-J/n$, the orthogonal
projection onto the subspace perpendicular to $\one$.

\begin{lemma}\label[lemma]{lem:polar}
The kernel of $S$ is $\R\one$. There is a transported matrix
$U\in\calA$ satisfying
\[
           U^\trans=-U,\qquad U^\trans U=UU^\trans=\Pi .
\]
\end{lemma}
\begin{proof}
Regularity gives $S\one=0$. By McCarthy and Benjamin~\cite[Proposition~1]{MB96},
deleting any vertex leaves a tournament whose skew adjacency matrix
has odd determinant. This gives the required rank $n-1$.
For a direct proof, reduce $S$ modulo two. The result is $J-I$,
whose kernel consists of the constant vectors since $n$ is odd. A nonzero minor
of order $n-1$ modulo two is also nonzero over $\R$. This proves the
kernel assertion. On the spectrum of the positive semidefinite matrix
$-S^2=S^\trans S$ define $f(0)=0$ and $f(t)=t^{-1/2}$ for $t>0$.
Then
\[
                           U=S f(-S^2)
\]
is the polar factor with value zero on the kernel. Polynomial
interpolation on the finite spectrum shows that $f(-S^2)$ is a
symmetric matrix in $\calA$ commuting with $S$. This gives skew
symmetry, and $-S^2f(-S^2)^2$ is the identity on the orthogonal
complement of the kernel and zero on the kernel. The formula commutes
with simultaneous permutations of rows and columns.
\end{proof}

\subsection{The number of outside profiles}

For $\varnothing\ne W\subsetneq V$ put $\overline W=V\setminus W$.
The \emph{profile} of $x\in\overline W$ is the function
$p_W(x):W\to\calC$ given by $p_W(x)(w)=\chi(x,w)$. The nonempty
fibers of $p_W$ are called profile classes. Let $h(W)$ be their number.

\begin{theorem}\label{thm:profiles}
If the coloring is primitive, then every nonempty proper $W$ satisfies
\[
          h(W)\ \ge\ \frac{(1-1/n)k\,|W|(n-|W|)}{3n^2}.
\]
In particular some profile class has size at most $6n^2/(k|W|)$.
\end{theorem}
\begin{proof}
Set $P_{xy}=U_{xy}^2/(1-1/n)$. By \cref{lem:polar} this matrix
is symmetric and doubly stochastic with zero diagonal. It is constant
on each constituent, since $U$ is constant on ordered colors and
skew-symmetric. Hence $P$ is a convex combination of the constituent
adjacency matrices divided by their degrees. The coefficient of
each constituent is the mass of its edges in one row of $P$.

We reproduce the cut argument of Chen and Li~\cite[proof of
(D.3.2)]{CL26}. Fix a constituent with adjacency matrix $A$, degree
$b$ and diameter $D$. On a shortest path of length $D$ the closed
neighborhoods of every third vertex are disjoint, since vertices
at distance at least three cannot have a common neighbor. Thus
$(\lfloor D/3\rfloor+1)(b+1)\le n$, and $D\le3n/b$.
Choose two independent uniform endpoints in order and a uniform
shortest path between them. For $1\le j\le D$ let $C_j(x,y)$ be
$1/(A^j)_{xy}$ when the distance from $x$ to $y$ is $j$, and zero
otherwise. The distance is the first nonnegative power of $A$ with
a positive entry at $(x,y)$, so $C_j$ is constant on colors and lies
in $\calA$.

For an oriented edge $(v,w)$ the expected number of traversals from
$v$ to $w$ is the $(v,w)$ entry of
\[
        \frac{1}{n^2}\sum_{j=1}^D\sum_{i=1}^j A^{i-1} C_j A^{j-i}.
\]
Indeed, for endpoints at distance $j$, the powers count the portions
before and after a prescribed $i$th step, and $C_j$ divides by the
number of shortest paths. The matrix is in $\calA$ and symmetric,
by reversing $i$ in the inner sum. Its entries on the $nb$ oriented
edges of this constituent are therefore all equal. Their sum is
the expected length, at most $D$. Endpoints in $\overline W,W$ in
this order require at least one entrance into $W$, so
\[
 \frac{|W|(n-|W|)}{n^2}
       \le \frac{D}{nb}\sum_{x\in\overline W,\,w\in W} A_{xw}.
\]
Dividing the cut size by $b$ gives a lower bound of
$|W|(n-|W|)/(nD)\ge k|W|(n-|W|)/(3n^2)$. Averaging over the
constituents proves the same bound for the mass of $P$ on the cut.

Finally, $R=U[\overline W,W]$ has operator norm at most one by
\cref{lem:polar}. Equal profiles give identical rows of $R$. Each
nonzero singular value contributes at most one to $\|R\|_{\fro}^2$,
so
\[
     h(W)\ge\rk R\ge\|R\|_{\fro}^2
       =(1-1/n)\sum_{x\in\overline W,\,w\in W}P_{xw}.
\]
This proves the first assertion. The smallest class has size at most
$(n-|W|)/h(W)$, and $1-1/n\ge1/2$.
\end{proof}

\subsection{Extending a coset}

Chen and Li~\cite[Appendix~D.3.3]{CL26} use their cut estimate to
enlarge a set of already compared points by a whole batch of rows.
Here the rank bound in \cref{thm:profiles} lets us select a batch
by the sizes of the profile classes. To determine their motion we
use the encoding of labels as hyperedges from Ra{\ss}mann and
Schweitzer~\cite[Claim~5.4.2]{RS26}, with the pair colors towards
the current set as labels.

\begin{proposition}\label[proposition]{prop:extend}
Suppose both inputs are primitive with the same $n,k$. Let $W,W'$
be nonempty sets of equal size and let $\calT$ be a coset contained
in $\Iso(T[W],T'[W'])$. We can compute all isomorphisms carrying
$W$ to $W'$ with restriction in $\calT$, using polynomial additional
work and polynomially many recursive calls of order at most
\[
                         \frac{6n^2}{k|W|}.
\]
\end{proposition}
\begin{proof}
The source group of $\calT$ is solvable as a subgroup of
$\Aut(T[W])$. If $W=V$, return $\calT$. Otherwise select on both
sides all profile classes of size at most $6n^2/(k|W|)$, using
the current sets $W,W'$. The selection is preserved by any desired
map, and \cref{thm:profiles} guarantees progress. Compute the internal
comparisons between selected classes by recursion and give their
types common names. An empty internal comparison merely distinguishes
two types. It need not rule out a matching of all the classes.

For a selected class $B$ of type $\tau$ with profile $p_B$ form the
hyperedge
\[
         \{(w,p_B(w)):w\in W\}\ \cup\ \{a_\tau\}
\]
on $W\times\calC$ together with distinct extra points $a_\tau$,
one for each type on either side. The coset acts through the first
coordinate and fixes all type points. Compare the two hypergraphs
under this coset by \cref{thm:solvable}, retaining the old points.
In fact, a map $f$ on $W$ sends the edge of $B$ to that of $B'$
exactly if the types agree and $p_{B'}(f(w))=p_B(w)$ for every
$w\in W$. Every surviving map determines a unique bijection of the
selected classes, because their profiles are distinct. Append these induced
maps to the representative and generators. This is an action of the
same solvable group on the old points and the class indices jointly.

Apply \cref{lem:lift}, imposing the arcs on the entire enlarged set.
Every desired isomorphism passes the hypergraph test and extends
through this lift. Conversely the enlarged coset consists of
isomorphisms restricting to the previous coset. The induction
invariant is that the current coset contains the restrictions of
all desired global maps, and every member is a tournament isomorphism
on its domain respecting the initial constraint. A member can fail
to extend further without affecting this invariant. Repeat until the
whole vertex set is reached, failing if the coset of maps on the
current domain becomes empty.
There are at most $n$ stages, with polynomially many classes and
comparisons per stage. The bound on their orders can only decrease.
\end{proof}

The proof uses the discrete colors to compute the profiles. The
matrix $U$ is needed for the estimate only. We next use an approximation
to $U$ as actual input to the local search.

\section{A local search on the vertex set}\label{sec:search}

A trial with named classes covers an isomorphism if the isomorphism
carries the specified sets and classes to their counterparts and one
linear map simultaneously transports all their names, as in
\cref{lem:names}.

\begin{proposition}\label[proposition]{prop:search}
There is an absolute $0<\delta<1/4$ such that, for
$\varepsilon=\delta/4$, the following
holds. On two primitive inputs with $k>n^{1-\varepsilon}$ we can
reject nonisomorphic inputs, produce corresponding nontrivial
partitions preserved by every isomorphism, or list trials of the
following forms covering all isomorphisms.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Corresponding subsets $W,W'$ with
$n^\delta\le |W|=|W'|\le n^{1-\delta}$.
\item Corresponding subsets of equal size at least $n^\delta$,
partitioned into classes of size at most $\sqrt n$. The classes
have distinct names on each side, which are nonempty subsets of
a common $\F_p^e$ with $e\log p=O(\log n)$.
\end{enumerate}
The total deterministic time, including listing all trials, is
$n^{O(\log\log n)}$. No recursive tournament comparisons are used.
\end{proposition}

Only coverage is required. A map that passes the conditions of a trial
may still fail to extend to an isomorphism. The proof occupies this
section and \cref{sec:large}, where we apply \cref{in:high,in:doubling}
in the large fourth-product case.

\paragraph{Choice of constants.}
Set $m=n$ and $u=\log n$. Use the radius $R$ and constants from
\cref{in:doubling}. Choose $\eta$ sufficiently small for both
\cref{in:high,in:doubling}
and so that $(1+2C_2)\eta\le\theta/4$, increasing $C_2$ to at least
one if needed. Fix $0<\rho<10^{-3}$, then $\beta$ as in
\cref{in:high}, and an even integer $a$ with $a\beta>20$.
Choose $\kappa$ sufficiently small for \cref{in:high} and the estimates
below. In particular require $100\kappa<\beta$ and, eventually,
\begin{equation}\label{eq:QE}
      Q=\lfloor u/10^5\rfloor,\qquad
      E=\lceil(16a+4)\kappa u\rceil\le Q/1000 .
\end{equation}
Use the resulting fixed arity $s$ and constant $c$ of \cref{in:high}.
Take $0<\delta\le\min\{\kappa/100,c,10^{-7}\}$ and
$\varepsilon=\delta/4$. The exponents can be fixed rational numbers.
All comparisons with rational powers of $n$ can therefore be made
by raising to fixed integer powers. Floors and ceilings of rational
multiples of $\log n$ can likewise be computed by integer comparisons.

\subsection{Rational functions from the polar factor}

We need a matrix which is both accurately normalized and computed
in a way that commutes with every relabeling. Even when there is
only one constituent, the skew adjacency matrix distinguishes the two
directions of each pair.

\begin{lemma}\label[lemma]{lem:round}
In polynomial time one can compute a transported rational
skew-symmetric matrix $B\in\calA$ of polynomial bit length such that
$\|B-U\|_{\op}\le n^{-12}$.
\end{lemma}
\begin{proof}
We use the Newton--Schulz iteration for the polar factor, a member
of the family studied by Bj{\"o}rck and Bowie~\cite{BB71}. The update
$A\mapsto A(3I-A^\trans A)/2$ in \cite[equation~(6.5)]{NH12}
reduces to $F(A)=(3A+A^3)/2$ for skew-symmetric $A$. We give the
convergence and bit bounds here since $S$ has a kernel and the
rounding must commute with relabeling.

Start at $A_0=S/n$ and first consider exact iteration.
In an orthonormal basis the nonzero blocks of
$A_0$ are positive multiples of the two-dimensional skew matrix with
upper right entry $1$ and lower left entry $-1$. A block parameter
$t$ is replaced by $h(t)=(3t-t^3)/2$. All initial parameters lie in
$[n^{-n},1]$. Indeed $\|S\|_{\op}\le\|S\|_{\fro}\le n$, and the
product of the nonzero singular values of $S$ is at least one.
For the latter claim, $S$ is normal, so this product is the absolute
value of the lowest nonzero coefficient of its characteristic
polynomial, a nonzero integer.

The function $h$ maps $[0,1]$ into itself, satisfies $h(t)\ge11t/8$
on $[0,1/2]$, and on $[1/2,1]$ satisfies
\[
             1-h(t)=(1-t)^2(2+t)/2\le 3(1-t)/4.
\]
Thus after $N=100(n+1)\lceil\log(2n)\rceil$ steps the exact iterate
is within $n^{-12}/2$ of $U$ in operator norm. Indeed the first
$N/2$ steps suffice to reach $1/2$ since $(11/8)^{N/2}>n^n$,
and $(3/4)^{N/2}<n^{-12}/2$. On the kernel all iterates vanish.

For the actual computation round each entry after each step to the
nearest multiple of $2^{-10N}$, breaking ties towards zero. This
odd rounding rule preserves skew symmetry and constancy on colors.
The iteration and rounding commute with relabeling. Let $e_i$ be the
operator norm of the error from the exact iterate after $i$ steps.
While $e_i\le1$, the rounded and exact norms are at most two and one,
respectively. Telescoping the difference of the cubes and bounding
the rounding error by its Frobenius norm gives
\[
                 e_{i+1}\le8e_i+n2^{-10N},\qquad e_0=0 .
\]
Summing yields $e_i\le n8^N2^{-10N}<n^{-12}/2$ throughout by
induction. A cubic followed by rounding uses polynomial bit length
at every step. The final rounded iterate is the required $B$.
\end{proof}

All diagonal entries of $B^\trans B$ are equal. Define
\begin{equation}\label{eq:CH}
    \lambda=(B^\trans B)_{ii},\qquad C=B/\sqrt{\lambda},
                   \qquad H_{ij}=C_{ij}^2 .
\end{equation}
By \cref{lem:polar,lem:round},
$\|B^\trans B-\Pi\|_{\op}=O(n^{-12})$, so
$\lambda=1-1/n+O(n^{-12})>0$ and $\|C\|_{\op}^2\le2$.
All columns and rows of $C$ have norm one by skew symmetry. Thus
$H$ is doubly stochastic, symmetric with zero diagonal and constant
on each constituent. Each nonzero entry occurs at least $k$ times
in its row, giving $H_{ij}\le 1/k$.

For independent uniform $x,y\in V$ define
\begin{equation}\label{eq:g}
       g_i(x,y)=nC_{xi}C_{yi},\qquad
       M_{ij,kl}=\E g_i g_j g_k g_l
           =\left(n\sum_{x\in V} C_{xi}C_{xj}C_{xk}C_{xl}\right)^2 .
\end{equation}
The functions and moments are transported and rational, since
$C_{xi}C_{yi}=B_{xi}B_{yi}/\lambda$. In particular $M$ is entrywise
nonnegative as well as positive semidefinite. Independence gives
\begin{equation}\label{eq:g-bounds}
   \E g_i^2=1,\qquad |g_i|\le n/k\le n^\varepsilon,\qquad
   \E g_i g_j=((C^\trans C)_{ij})^2=O(n^{-2})\quad(i\ne j).
\end{equation}
For the last equality use the off-diagonal entries of $\Pi$ and the
operator norm estimate above. This verifies \eqref{eq:momentinput}
on all $n$ original vertices. Each outcome is specified by just two
vertices. This is the point at which our construction replaces the
spectral preprocessing of \cite[Sections~4.14 and 4.18]{DGMN}.
As in the construction of overlaps in \cite[Section~1.3]{DGMN},
taking products on two independent samples guarantees the signs of
the second and fourth moments even though the entries of $C$ have
both signs. In particular we need no nonconstant coloring of
unordered pairs when there is only one constituent.

\subsection{Building the rows}

We specialize the simultaneous updates of \cite[Section~4.13]{DGMN}.
The reverse membership test that enforces exchange and the use of
prefixes to obtain many independent witnesses also appear in
Chen and Li~\cite[Section~5.1, Lemma~5.1]{CLQ26} for quasigroups.
Here the additional tests use fourth products on tournament vertices.
For a parameter set of size $t$ let
\[
      \alpha_t=
      \begin{cases}
           \kappa/32 & t=0,1,\\
           \kappa & 2\le t\le s .
      \end{cases}
\]
A set tested at these parameters is \emph{small} if it has size at
most $n^{\alpha_t}$ and \emph{large} if it has size at least
$n^{1-\alpha_t}$. Otherwise it is \emph{intermediate}. In that case
we can use it in a trial of type~\textup{(i)} of \cref{prop:search}.

Initialize $D(P)=P$ for all $|P|\le s$. Each pass reads the preceding
table, retains all entries and makes the following additions
simultaneously.
\begin{enumerate}
\item Add $D(P\setminus\{x\})$ to $D(P)$ for $x\in P$, and add
$D(Px)$ to $D(P)$ for each $x\in D(P)$ whenever the row exists.
\item For $|P|<s$ and $y\in V$, test
$S(P,y)=\{x:y\in D(Px)\}$ at the parameters $Py$.
If small, add $S(P,y)$ to $D(Py)$. If large, add $y$ to $D(P)$.
\item Run the tests of \cref{in:high}, together with the following
three tests. Consider the ordered triples $(i,j,k)$ independent in
the current rows that admit some $l$ with $M_{ij,kl}>n^{-\beta}$.
For each prefix of length zero, one or two, test the set of possible
next entries among these triples. For every test in this step add a
small solution set to the row of its parameters. Leave large sets
alone.
\item For each ordered triple $(i,j,k)$ insert into $D(\{i,j,k\})$
every $l$ for which $M_{ij,kl}>n^{-\rho}$. Use all orders and allow
repetitions.
\end{enumerate}
For provisional rows the test for independence scans the given order.
The tests in \cref{sec:extraction} use the same old table as the
other updates, even when some of the axioms fail at that pass.
Check for intermediate sets in the tests of steps 2 and 3 and in
every updated row. Stop at the first pass with such a set, or when
there is no change.

\begin{lemma}\label[lemma]{lem:rows}
The procedure takes polynomial time. It either gives trials of
type~\textup{(i)} covering all isomorphisms, yields a transported
nontrivial partition, or terminates with simple rows satisfying the
closure and exchange axioms, the size and test conditions and
condition~\textup{(i)} of \cref{in:high}.
\end{lemma}
\begin{proof}
Suppose all old rows are small. Step 1 adds at most
$(s+n^\kappa)n^\kappa$ elements at any destination.
Since $\sum_y |S(P,y)|=\sum_x|D(Px)|\le n^{1+\kappa}$, the large
tests in step 2 add at most $n^{2\kappa}$ elements to $D(P)$.
For a fixed destination there are only constantly many ways to
place the parameters of small tests in steps 2 and 3, since $s$
and the test family are fixed. These add $O(n^\kappa)$ elements.

For a fixed triple let $L$ be the set of qualifying fourth entries
in step 4, with $h=|L|$. By Cauchy--Schwarz and \eqref{eq:g-bounds},
\[
 h^2 n^{-2\rho}
   \le \E(g_i g_j g_k)^2\ \E\left(\sum_{l\in L}g_l\right)^2
   \le n^{6\varepsilon}\bigl(h+O(n^{-2})h^2\bigr).
\]
Thus $h\le 2n^{2\rho+6\varepsilon}$ for large $n$. Again only
constantly many triples have a specified parameter set. The total
size of any updated row is consequently $o(n^{1-\kappa})$. A row
cannot jump from small to large. The initial rows are small, and
each strict pass makes at least one of the $O(n^{s+1})$ possible
insertions. Evaluation takes polynomial time per pass.

All the updates commute with transport. If a set is intermediate,
choose one such test or updated row on the source. Try all images
of its parameters on the target, using the same pass, test and
placement of positions. Keep corresponding sets of equal size.
The number of trials is polynomial and the true images work for
every isomorphism. Incompatible stopping behavior of the two inputs
rules out an isomorphism.

At stability step 1 gives monotonicity and deletion of redundant
arguments. If $y\in D(Px)\setminus D(P)$ then $S(P,y)$ cannot be
large, so step 2 gives $x\in D(Py)$. Step 3 implies
\eqref{eq:supply}, and step 4 gives the required fourth-position
condition. Every row is small. If $D(\varnothing)$ is nonempty,
it and its complement give a nontrivial named partition. Otherwise
$y\in D(\{x\})$ implies $x\in D(\{y\})$ by exchange, so the two
singleton rows agree by redundancy. Thus the distinct singleton
rows partition $V$. If one has size greater than one this partition
is nontrivial, since every such row has size at most $n^{\kappa/32}$.
In the remaining case the rows are simple.
\end{proof}

From now on use the simple stable rows. Any quadruple of weight above
$n^{-\rho}$ has rank at most three. At rank three it is a four-element
circuit. Indeed deleting any position preserves the rank, so each
remaining triple is independent, which also excludes repetitions.

\subsection{When fourth products on circuits are small}

Suppose no rank-three quadruple has weight greater than $n^{-\beta}$.
Choose $a$ independent uniform pairs $(x_b,y_b)$ and form the random vector
$P$ and the vector $Z$ of its unequal-index products,
\[
       P_i=\prod_{b=1}^{a}g_i(x_b,y_b),\qquad
       Z_{st}=P_sP_t\quad(s\ne t),
\]
where the coordinates of $Z$ are indexed by ordered pairs.
With $Q,E$ from \eqref{eq:QE} we have
\begin{equation}\label{eq:grams}
 \E P_i^2=1,\quad P_i^2\le2^E,\quad
 \|\E PP^\trans\|_{\op}\le2,\quad
 \|\E ZZ^\trans\|_{\op}\le2^E,\quad
 H_{is}\le 2^E/n .
\end{equation}
Indeed, the first two bounds and the last follow from
\eqref{eq:g-bounds} and $k>n^{1-\varepsilon}$. Distinct entries of
$P$ have inner product at most $(O(n^{-2}))^a$. In the second Gram
matrix the entry at $(s,t),(i,j)$ is $M_{st,ij}^a$. There are at most
$n^{2\kappa}$ pairs $(i,j)$ in $D(\{s,t\})^2$, costing at most
$n^{16a\kappa}$ each by \eqref{eq:momentinput}. Otherwise the union
has rank at least three. At rank three use the assumption of this
case, and at rank four use the fourth-position condition. Each such
entry is at most $n^{-a\beta}<n^{-20}$. The maximum absolute row
sum bounds the operator norm of either symmetric matrix, proving
\eqref{eq:grams}.

\begin{lemma}\label[lemma]{lem:squaring}
For $C,H$ as in \eqref{eq:CH} and the vector $P$ above satisfying
\eqref{eq:grams}, one can specify a subset of $V$ of size in
$[n2^{-400Q},n2^{-Q}]$ by $O(\log(u+2))$ outcomes of $P$ and a
transported deterministic polynomial-time computation. The outcomes
can be found deterministically in polynomial time.
\end{lemma}

We prove the lemma in \cref{sec:squaring}, specializing the squaring
argument of \cite[Lemmas~3.5 and 4.21]{DGMN} to the available matrix
$C$. Here an outcome means the ordered $2a$-tuple of vertices used to
form $P$, even when different tuples give the same vector. Trying
all images of the chosen outcomes, in order, costs $\cost{u}$ time.
Every isomorphism transports the computation in the trial using its
actual images. Since $\delta\le10^{-7}$, for large $n$ we have
\[
             n^\delta\le n2^{-400Q}\le n2^{-Q}\le n^{1-\delta}.
\]
This gives trials of type~\textup{(i)}.

\section{Large fourth products and linear names}\label{sec:large}

Suppose now that some ordered rank-three quadruple has weight greater
than $n^{-\beta}$. We first check the two counting hypotheses in
\cref{in:high}. Then we prove that the changes of alphabet in
\cref{in:doubling} preserve enough occurrences to give the sizes
required in \cref{prop:search}.

\subsection{Circuits and the common-pair estimate}

The quadruple is a circuit, since $\beta<\rho$. Thus the prefix tests
of step 3 in the construction of the rows have a nonempty starting
set. At each prefix admitting a completion, every possible next
entry lies outside the row of the prefix by independence. By
\eqref{eq:supply} there are at least $n^{1-\kappa}$ choices for
it. This gives at least $n^{3-3\kappa}$ ordered independent triples
with a fourth entry of weight above $n^{-\beta}$. Each completion
has rank exactly three by the fourth-position condition. This proves
condition~\textup{(ii)} of \cref{in:high}.

\begin{lemma}\label[lemma]{lem:saturation}
Among ordered rank-three quadruples with $M_{ij,kl}>n^{-3\beta}$,
at most $n^{3-2900\beta}$ fail to be saturated at $3\beta$.
\end{lemma}
\begin{proof}
We give the trace argument of \cite[Lemma~5.2 and Section~4.18]{DGMN}
with the moment bounds of \eqref{eq:g-bounds}.
Take $b\in\{3\beta,3B_0\beta\}$. In either case $B_0b<\rho$.
Fix one pairing of the positions, and regard the quadruples of rank
three with $M_{I,K}>n^{-b}$ as ordered edges between ordered pairs.
They are circuits. For fixed $I$ there are at most $n^{1+\kappa}$
possible $K$, since the first member of $K$ determines, with $I$,
a row containing the second.

Let $h$ count the edges that have fewer than $n^{1-B_0b}$ common
pairs in this pairing. Let $D$ in this proof denote the matrix equal
to $M$ on precisely those edges and zero elsewhere. It is symmetric.
Since $M$ is positive semidefinite, Frobenius Cauchy--Schwarz applied
to $M^{1/2}$ and $M^{1/2}D$ gives
\begin{equation}\label{eq:trace}
       h^2 n^{-4b}\le(\tr(MD))^2
             \le\tr(M)\tr(MD^2),\qquad \tr(M)\le n^{2+4\varepsilon}.
\end{equation}
The left inequality holds because each retained entry contributes
its square. The trace bound uses $M_{I,J}\le n^{4\varepsilon}$
for every $I,J$.

Fix a retained edge $I,K$ in the sum
$\tr(MD^2)=\sum_{I,K}D_{K,I}\sum_J M_{I,J}D_{J,K}$.
There are at most $n^{1+\kappa}$ possible $J$ with $D_{J,K}>0$.
Those with $M_{I,J}\le n^{-B_0b}$ contribute at most
$n^{1+\kappa-B_0b+8\varepsilon}$ including the outer factor.
Otherwise $r(I,J)\le3$. If $r(I,J)=2$ or $r(I,J,K)\le3$, both
members of $J$ lie in the row of $I\cup K$, giving at most
$n^{2\kappa}$ choices. In all remaining cases $r(J)=2$ because
$(J,K)$ is a circuit, and submodularity gives
\[
           r(I,J,K)\le r(I,J)+r(J,K)-r(J)=4.
\]
Equality holds, so these $J$ are common pairs for the failed test.
There are fewer than $n^{1-B_0b}$ of them. Since $2\kappa<1-B_0b$,
we obtain
\[
 \tr(MD^2)=O\bigl(h n^{1-B_0b+\kappa+12\varepsilon}\bigr),\qquad
 h=O\bigl(n^{3-(B_0-4)b+\kappa+16\varepsilon}\bigr),
\]
where the second estimate follows from \eqref{eq:trace} for $h>0$
and is immediate otherwise. Summing over the three pairings changes
only the constant. Write $h_b$ for the resulting bound on the number
of quadruples failing goodness at $b$.

Now put $b=3\beta$. At a good edge for which the additional saturation
condition fails in a given pairing, at least $n^{1-B_0b}$ choices
of $J$ have one incident edge failing goodness at $B_0b$. Each such
bad incident edge accounts for $O(n^{1+\kappa})$ configurations,
by the degree bound at $B_0b$ for the other edge. Thus the number
of failures of saturation, including the first failures, is at most
\[
 \begin{split}
     h_b+O(h_{B_0b}n^{\kappa+B_0b})
      &=O\bigl(n^{3-2988\beta+\kappa+16\varepsilon}
        +n^{3-995\cdot3000\beta+2\kappa+16\varepsilon}\bigr)\\
      &\le n^{3-2900\beta}.
 \end{split}
\]
Here we used $100\kappa<\beta$ and $\varepsilon\le\kappa/400$.
\end{proof}

All hypotheses of \cref{in:high} now hold. In particular the tests
used to supply independent witnesses were included on the original
vertices before stabilization. A subset output gives
\cref{prop:search}\textup{(i)} by the choice of $\delta$. We analyze
the other output next.

\subsection{From occurrences to subsets of a vector space}

\begin{lemma}\label[lemma]{lem:addresses}
Starting with corresponding tables and occurrences as in
\eqref{eq:occ}, \cref{in:doubling} yields trials of the two forms in
\cref{prop:search} in $\cost{u}$ time. They cover every bijection of
the original indices admitting a transport of the given tables and
occurrences.
\end{lemma}
\begin{proof}
We follow the changes of alphabet in \cite[Section~4.19]{DGMN}.
Keep a multiset of occurrences on the original indices. At any stage
where some address carries more than $n^\theta$ distinct indices,
choose such an address and return its set of indices, trying all
target addresses. This cannot happen initially since $\eta<\theta$.
At the first such stage there are at most $n^{0.01+\theta}$ indices
at the address, as we verify below. This gives the first type of trial.

Write $A$ for the current alphabet. If \cref{in:doubling}\textup{(ii)}
applies, form $B,C,Y$ as there. Choose $z\in A-B$ retaining as
many occurrences $(i,x)$ with $x-z\in B$ as possible. Each occurrence
participates in $|B|$ shifts, by cancellation. The retained fraction
is therefore at least $|B|/|A-B|\ge2^{-C_2K(A)}$.
Replace each retained address by $b=x-z$. Translation is injective
on the surviving addresses. In the case of a new table, replace $b$
by $\psi(b)$, which is defined since $0\in B$ gives $B\subseteq C$.
Each new letter has at most $n^{0.01}$ preimages. This proves the
claimed bound at the first address exceeding $n^\theta$ indices.
Retain multiplicities throughout. There are never more than $n^\eta$
occurrences per index.

We check inductively that the table remains in the range of
\cref{in:doubling}. Since $0\in A$, we have $|A-A|\ge |A|$ and
$K(A)\ge0$. The sum of the values of $K(A)$ over any initial
sequence, including a pending change, is at most $2\eta u$ by the
factor $0.03$ at each renewal. Hence at least
\[
                    n^{1-\eta}2^{-2C_2\eta u}\ge n^{1-\theta/4}
\]
occurrences survive, even after a pending shift. The initial bound on
$|A|$ and $|A'|\le |C|\le |Y|\le |A|2^{C_2K(A)}$ give
$|A|\le n^{1+(1+2C_2)\eta}$ throughout. The same upper bound holds
for $|Y-C|$ at a pending change. Before the address test succeeds,
each letter accounts for at most $n^{\theta+\eta}$ occurrences.
Consequently
\[
        n^{1-2\theta}\le n^{1-\theta/4-\theta-\eta}
          \le |A|\le n^{1+(1+2C_2)\eta}\le n^{1+\theta/2}.
\]
These estimates also hold at the initial application by
\eqref{eq:occ}. This proves the induction.

Suppose the output is a list of sets instead of a new table. Choose
one $E_0\subseteq Y$ in the list. For $w\in Y-C$ retain occurrences
with $b+w\in E_0$. Averaging over $w$ gives some choice retaining at
least $n^{1-\theta/4}|E_0|/|Y-C|$ occurrences. They involve at least
\[
          n^{1-\theta/4-\eta} n^{0.01}/n^{1+\theta}\ge n^{0.009}
\]
distinct indices. At most $|E_0|$ old addresses can contribute by
cancellation, hence at most $n^{0.99+\theta}\le n^{0.991}$ indices
are involved. Return this set of indices.

Finally, in \cref{in:doubling}\textup{(i)} choose an occupied letter
as origin. Let $W$ be the set of indices with at least one occurrence.
Then $|W|\ge n^{1-\theta/4-\eta}\ge n^{0.999}$. Give each such
index the set of vector labels of all its surviving addresses,
discarding multiplicities now. Partition $W$ by equality of these
names. Each class shares at least one address, so it has at most
$n^\theta$ members. The space has log size at most
$\log |A|+C_3K(A)=O(u)$. After arbitrary choices of bases on the two
sides, a transport respecting the origin moves all names by a single
element of $\GL(e,p)$.

The value of $K(A)$ starts at most $\eta u$ and decreases by a
constant factor at every change until the terminal condition holds.
There are $O(\log(u+2))$ changes. We may take the threshold $K_*$
integral as in the proof of \cite[Proposition~5.3]{DGMN}. The two
terminal tests compare $|A-A|$ with $2^{K_*}|A|$, and $p|A|^4$
with $|A-A|^4$, so no logarithms need to be approximated.

At each stage enumerate all target images of the chosen shifts, set,
address or origin. There are polynomially many possibilities, since
all sets of short words are explicit and the radius is fixed.
Keep only branches agreeing in the sizes of the alphabets and their
difference sets, the number of surviving occurrences and the outcome
of each case distinction. Thus a branch with incompatible data never
enters the next call outside its size and doubling bounds. A transport
sends $x-z$ to the corresponding difference and intertwines the two
maps $\psi$, so the branch using the actual images agrees at every
stage. The number of trials and total work are therefore $\cost{u}$.
\end{proof}

\begin{proof}[Conclusion of the proof of \cref{prop:search}]
Compute \eqref{eq:g} and construct the rows on both inputs.
\Cref{lem:rows} handles intermediate sets and nontrivial partitions.
With simple rows, the small-product case is covered by
\cref{lem:squaring}. In the other case the prefix count and
\cref{lem:saturation} permit the use of \cref{in:high}, followed if
necessary by \cref{lem:addresses}. The product of the trial bounds
is still $\cost{u}$. Inconsistent invariant data permit rejection.
For a trial one checks the sizes, and in the second form also the
prime and dimension, discarding incompatible choices. Each genuine
isomorphism transports the initial functions and the entire sequence
of simultaneous updates, so at least one of its trials survives.
\end{proof}

\section{The isomorphism algorithm}\label{sec:algorithm}

\begin{proof}[Proof of \cref{thm:main}]
Fix $\delta,\varepsilon$ as in \cref{prop:search}. Use exhaustive
search up to a sufficiently large absolute order. Each recursive
call begins with the two ordinary input tournaments of that call.
Reject different orders. Compute the joint stable pair coloring and
reject incompatible color counts.

\paragraph{Reductions without image choices.}
If there is more than one vertex color, compare the named vertex
classes and impose the cross-arcs. Otherwise, if a constituent is
disconnected, take the first such constituent in the common color
order. Its components form a nontrivial partition since its degree
is positive. Compare the partitions by the procedure following
\cref{lem:quotient}. If the constituent on the other side has
incompatible components, reject. We use the same procedure for any
nontrivial partition supplied by \cref{prop:search}. All these
partitions are transported by every isomorphism.

\paragraph{Reductions with image choices.}
The remaining inputs are primitive. If $k\le n^{1-\varepsilon}$,
take the first constituent of minimum degree and use
\cref{lem:sparse}. The extra graph condition is automatic for every
isomorphism. Otherwise use \cref{prop:search}. Apart from its
partition and rejection outcomes, process each trial as follows.
In case~\textup{(i)} compute $\Iso(T[W],T'[W'])$ recursively.
In case~\textup{(ii)} use \cref{lem:names}, with recursive calls on
classes of size at most $\sqrt n$. The resulting coset on $W$ in
either case contains every restriction of an isomorphism covered by
the trial. Use \cref{prop:extend} on this coset. Its recursive calls
have order at most
\[
           \frac{6n^2}{k|W|}
               \le 6n^{1+\varepsilon-\delta}
               \le n^{1-\varepsilon}
\]
for large $n$, since $\delta=4\varepsilon$.
All other recursive calls in a reduction with image choices also
have order at most $n^{1-\varepsilon}$.

\paragraph{Correctness.}
The orders strictly decrease, so assume by induction that every
recursive result is the full coset. The reductions without choices
preserve every isomorphism by the partition and lifting arguments.
In the rooted procedure each isomorphism occurs for the image of
the fixed root. In the large-degree case each occurs in some trial
by \cref{prop:search} and survives the extension in that trial.
All maps returned on the full vertex set have been checked against
every arc. Thus \cref{lem:merge} gives precisely the full coset or
rejection. We reduce the generator list after every return.

\paragraph{Time bound.}
It is important that a very unbalanced named split costs only
polynomial overhead in the entire recursion between successive
image choices. For each reduction without choices the sum of the
fifth powers of the child orders is at most the fifth power of the
parent order. For named parts this follows from
$\sum_i n_i^5\le(\sum_i n_i)^5$. For $b$ equal parts we have
\[
      3b^2(n/b)^5+b^5
         \le n^5\bigl(3/b^3+(b/n)^5\bigr)\le n^5
                      \qquad(2\le b\le n/2).
\]
Stop a recursion tree at the first reductions with image choices or
at leaves. Each level has at most $n^5$ nonempty calls and there are
at most $n$ levels. The work at each node without choices, including
finding a partition by \cref{prop:search} when needed, is bounded
by $n^{O(\log\log n)}$ apart from its children. Each stopped node
with choices uses at most this much additional time and this many
recursive calls. This bound includes merging the cosets, since the
permutation group computations are polynomial in the total length
of their input lists.

For the maximum time $F(n)$ on orders at most $n$, increasing a
constant $C$ if necessary gives
\[
     F(n)\le n^{C\log\log n}
                 \bigl(1+F(\lfloor n^{1-\varepsilon}\rfloor)\bigr).
\]
At the $i$th iteration the log order is at most
$(1-\varepsilon)^i\log n$. Summing the logarithms of the factors
down to the base case gives
\[
        \log(1+F(n))
            =O\left(\log n\,\log\log n
                      \sum_{i\ge0}(1-\varepsilon)^i\right)
            =O(\log n\,\log\log n).
\]
This proves the claimed bound.
\end{proof}

\begin{corollary}\label[corollary]{cor:subset}
Fix a rational $0<\delta<1/4$. Suppose that on any two primitive inputs with
$k>n^{1-\delta/4}$ one can list, in polynomial time, pairs of
corresponding subsets of size in $[n^\delta,n^{1-\delta}]$ covering
all isomorphisms. Then tournament isomorphism, including computation
of the full coset, is solvable in polynomial time.
\end{corollary}
\begin{proof}
Use this list in place of the local search. Only the first kind of
trial occurs, so the comparisons on its subsets and the extension
use no input from \cref{sec:inputs}. The same fifth-power estimate
gives $F(n)\le n^{O(1)}(1+F(\lfloor n^{1-\delta/4}\rfloor))$.
The geometric sum now gives $\log(1+F(n))=O(\log n)$.
\end{proof}

\clearpage
\appendix
\section{Finding a subset by squaring the number of functions}
\label[appendix]{sec:squaring}

We prove \cref{lem:squaring}. The proof uses the method of
\cite[Lemmas~3.5 and 4.21]{DGMN}. The matrix $C$ in \eqref{eq:CH}
allows us to give a direct argument. We will associate with each
vertex a vector of function values. If the functions are linearly
independent, at least as many different vectors must occur as there
are functions. Starting with two functions, each step replaces $t$
functions by $t^2$ using just two more outcomes of $P$. The difficulty
is to keep the functions independent without having to prescribe a
different outcome for each function.

\subsection{The estimates to be maintained}

Recall \eqref{eq:QE} and \eqref{eq:grams}. In particular
$E\le Q/1000$, $n\ge 2^{10^5Q}$, $H_{is}=C_{is}^2\le2^E/n$,
$H$ is doubly stochastic and $\|C\|_{\op}^2\le2$. Put $K=2^{100Q}$.
At a stage with $t$ functions $x_1,\ldots,x_t:V\to\R$ we also
maintain weights $\ell_s$ for $s\in V$. We require
\begin{equation}\label{eq:caps}
    |x_j(s)|\le K,\qquad 0\le\ell_s\le2^{2Q},\qquad
                   1\le\bar\ell=\frac1n\sum_s\ell_s<4 .
\end{equation}
For a test vector $R$, either $\one$ or an independent copy of $P$,
put
\[
  G_i(R)_{jl}=\sum_s H_{is}R_s^2x_j(s)x_l(s),\qquad
  L_i(R)=\sum_s H_{is}R_s^2\ell_s .
\]
Thus $G_i(R)$ is a weighted Gram matrix. We measure its deviation
from a scalar matrix by
\[
 \begin{split}
   \nu_i&=L_i(\one),\qquad
   \Delta_i(R)=\|G_i(R)-L_i(R)I_t\|_{\max},\\
   \bar\Delta_i&=\E_R\Delta_i(R),\qquad
   \omega=\frac1n\sum_i\bigl(\Delta_i(\one)+\bar\Delta_i\bigr),
 \end{split}
\]
where $I_t$ is the $t$-dimensional identity and $\E_R$ averages a
copy of $P$. We have
\[
   \E_R L_i(R)=\nu_i,\qquad \frac1n\sum_i\nu_i=\bar\ell,
       \qquad \nu_i\le (2^E/n)\sum_s\ell_s\le 4\cdot 2^E .
\]
The two tests will serve different purposes. The constant test gives
independence at the end. The random test controls the transition to
the next stage.

\subsection{Two initial functions}

Take an outcome $D$ of $P$, initially viewed as random, and put
\[
 x_1(s)=\sqrt{|D_s|},\qquad x_2(s)=\sgn(D_s)x_1(s),
                   \qquad \ell_s=x_1(s)^2 ,
\]
where the sign at zero is taken to be positive.
For a fixed $R$ only the off-diagonal entries contribute to the
discrepancy. They are $\sum_s H_{is}R_s^2D_s$, whose second moment
in $D$ is at most
\[
     \|\E PP^\trans\|_{\op}\sum_s H_{is}^2R_s^4
              \le 2^{3E+1}/n .
\]
Here $\sum_s H_{is}^2\le2^E/n$. Round $x_1(s)$ down to a multiple
of $2^{-\lceil4\log n\rceil}$ and redefine $x_2(s),\ell_s$ by the
same formulas. The change in $x_1(s)^2$ is at most
$2\cdot 2^{E/4}n^{-4}$. Since $\sum_s H_{is}R_s^2\le2^E$,
the discrepancy changes by at most $n^{-2}$ for large $n$.
Consequently the expectation of the rounded $\omega$ is at most
$2((2^{3E+1}/n)^{1/2}+n^{-2})$.

Before rounding, the mean weight is at most $2^{E/2}$ and its
expectation is at least $2^{-E/2}$, since
$1=\E D_s^2\le2^{E/2}\E|D_s|$. Thus with probability at least
$2^{-E-1}$ the unrounded mean is at least $2^{-E/2-1}$. On one
such outcome the rounded discrepancy satisfies
\[
          \omega\le
        2^{E+2}\left((2^{3E+1}/n)^{1/2}+n^{-2}\right)
\]
by averaging, and the rounded mean is at least $2^{-E/2-2}$.
Multiply the two functions by a common integral power of two and
the weights by its square so the mean lies in $[1,4)$. The squared
factor is at most $2^{E/2+4}$ and multiplies $\omega$ by that same
factor. We obtain \eqref{eq:caps} with $t=2$ and
$\omega\le 2^{-90Q}$, using $E\le Q/1000$ and $n\ge 2^{10^5Q}$.

\subsection{One squaring step}

Suppose \eqref{eq:caps} holds, $t<2^{Q+1}$ and
$\omega\le2^{-60Q}$. Keep precisely the rows $i$ for which
\[
         \nu_i\ge2^{-100Q},\qquad
         \Delta_i(\one)\le\nu_i/2,\qquad
         \bar\Delta_i\le\nu_i .
\]
The sum of $\nu_i/n$ over discarded rows is at most
$2^{-100Q}+3\omega$, by charging each failed test separately.
On a retained row let $a_i$ be the smallest integral power of two
at least $\nu_i^{-1/2}$. Thus $1\le a_i^2\nu_i<4$. Set $a_i=0$
on discarded rows.

Take independent $D,D'$ with law $P$ and define
\begin{align*}
     F_{ij}(D)&=\sum_s C_{is}D_s x_j(s),\\
     Y_{jl}(i)&=a_i F_{ij}(D)F_{il}(D'),\qquad
     \ell'_i=a_i^2 L_i(D)L_i(D').
\end{align*}
These $t^2$ functions are indexed by ordered pairs $(j,l)$.
Replace each value $Y_{jl}(i)$ with $0$ if $|Y_{jl}(i)|>K/4$.
Call the resulting functions $x'_{jl}$ and keep the weights
unchanged. Let $m'=n^{-1}\sum_i\ell'_i$ and let $\omega'$ be the
discrepancy for the new functions and weights before rescaling.
Independence gives
\begin{equation}\label{eq:mass}
 \E m'=\frac1n\sum_i a_i^2\nu_i^2\ge1-2^{-100Q}-3\omega,\qquad
 \ell'_i\le 4\cdot2^{2E}\nu_i\le16\cdot2^{3E},
\end{equation}
using $L_i(D)\le2^E\nu_i$. We claim that
\begin{equation}\label{eq:error}
                       \E\omega'\le24\omega+2^{-85Q}.
\end{equation}

\paragraph{Fourth moments.}
For a retained row, $G_i(\one)_{jj}\le3\nu_i/2$.
The expansion of $F_{ij}(D)^2$ consists of $G_i(D)_{jj}$ and
\[
      \sum_{s\ne r} C_{is}C_{ir}x_j(s)x_j(r)D_sD_r .
\]
The latter is a linear form in $Z(D)=(D_sD_r)_{s\ne r}$ with
squared coefficient norm at most $G_i(\one)_{jj}^2$.
Its second moment is at most $2^E G_i(\one)_{jj}^2$ by
\eqref{eq:grams}. Since $G_i(D)_{jj}\le2^E G_i(\one)_{jj}$, it follows
that
\begin{align}
  \E_D F_{ij}(D)^4
     &\le2(2^{2E}+2^E)(3\nu_i/2)^2\le2^{2E+5}\nu_i^2,
          \label{eq:Ffour}\\
  \E_{D,D'}Y_{jl}(i)^4
     &\le 2^{4E+14}\nu_i^2 .\label{eq:Yfour}
\end{align}
The second estimate uses independence and $a_i^4\le16/\nu_i^2$.
It also holds for discarded rows.

\paragraph{Off-diagonal terms in the two draws.}
Fix an output row $h$, a test $R$ independent of $D,D'$, and a
matrix entry indexed by $(j,l),(j',l')$. Before the deletion of large
values, the new Gram entry is
\[
   \sum_i H_{hi}R_i^2a_i^2
       F_{ij}(D)F_{ij'}(D)F_{il}(D')F_{il'}(D').
\]
Replace the first two factors $F$ by $G_i(D)_{jj'}$ and then the
last two by $G_i(D')_{ll'}$. We bound the two errors separately.
For the first replacement, condition on $D',R$ and put
$b_i=R_i^2a_i^2 F_{il}(D')F_{il'}(D')$. The error is a linear form in
$Z(D)$ whose coefficients are the off-diagonal entries of
\[
     \diag(x_j) C^\trans\diag\bigl((H_{hi}b_i)_i\bigr)
                         C\diag(x_{j'}).
\]
Here $\diag(v)$ is the diagonal matrix with diagonal $v$.
The squared Frobenius norm is at most
$K^4\|C\|_{\op}^2\sum_i H_{hi}^2 b_i^2$, by bounding the outside
diagonal factors in operator norm and using that every row of $C$
has norm one. The conditional second moment is therefore at most
$2^E$ times this bound by \eqref{eq:grams}.
Cauchy--Schwarz and \eqref{eq:Ffour} give
\[
    \E_{D'} b_i^2
       \le 2^{2E}(16/\nu_i^2)\,2^{2E+5}\nu_i^2
       \le 2^{4E+10}
\]
on retained rows, and $b_i=0$ elsewhere. For the second replacement
condition on $D,R$ instead and take $b_i=R_i^2a_i^2G_i(D)_{jj'}$.
The same second moment bound holds, since the Gram inequality
$|G_i(D)_{jj'}|\le\sqrt{G_i(D)_{jj}G_i(D)_{j'j'}}$ bounds this
entry by $2^E(3\nu_i/2)$. Using $\sum_i H_{hi}^2\le2^E/n$ and
$\|C\|_{\op}^2\le2$, each replacement thus costs at most
\[
                       (2^{6E+11}K^4/n)^{1/2}
\]
in expected absolute error, uniformly in the test.

\paragraph{Scalar terms.}
After both replacements the product at $i$ is
$G_i(D)_{jj'}G_i(D')_{ll'}$. Replacing these matrices by their scalar
approximations gives exactly the desired entry of
$(\sum_i H_{hi}R_i^2\ell'_i)I_{t^2}$. At a fixed $i$, before weighting,
the maximum entry error in the product is at most
\[
 L_i(D)\Delta_i(D')+L_i(D')\Delta_i(D)+\Delta_i(D)\Delta_i(D').
\]
The expectation of this expression is
$2\nu_i\bar\Delta_i+\bar\Delta_i^2\le3\nu_i\bar\Delta_i$ on
retained rows. This already controls the maximum over the $t^4$
entries. Multiplying by $a_i^2$, summing with weights $H_{hi}R_i^2$,
averaging in $h$ and adding both tests gives at most $24\omega$.
Indeed $a_i^2\nu_i\le4$, the columns of $H$ sum to one and
$\E_R R_i^2=1$.

\paragraph{Deleting large values.}
Replacing either of two factors $y,z$ by zero when its modulus exceeds
$K/4$ changes their product by at most $16(y^4+z^4)/K^2$.
This follows by bounding $|yz|$ by the larger of their squares.
By \eqref{eq:Yfour} and $\nu_i\le4\cdot2^E$, each fourth moment
is at most $2^{6E+18}$. Average the independent $R_i^2$ first.
Bounding a maximum by the sum over $t^4$ entries for this error and
the two off-diagonal errors, with both tests, gives
\[
  \E\omega'\le24\omega+
       4t^4(2^{6E+11}K^4/n)^{1/2}
          +2^{6E+25}t^4/K^2
       \le24\omega+2^{-85Q}.
\]
The final inequality uses $t<2^{Q+1}$, $K=2^{100Q}$,
$E\le Q/1000$ and $n\ge2^{10^5Q}$. This proves \eqref{eq:error}.

\paragraph{Choosing outcomes.}
By \eqref{eq:mass}, $\E[m'\one_{\{m'\ge1/2\}}]>1/4$.
Consequently there is a pair of outcomes with $m'\ge1/2$ and
$\omega'\le4m'(24\omega+2^{-85Q})$, since otherwise the expectation
would contradict \eqref{eq:error}. Rescale the functions by an integral
power of two and the weights by its square to restore the mean
to $[1,4)$. The factor on the functions is at most two and the
squared factor is at most $4/m'$. By the deletion rule and
\eqref{eq:mass} the bounds \eqref{eq:caps} hold again, and the
rescaled discrepancy satisfies
\[
                   \omega_{\rm new}\le384\omega+16\cdot2^{-85Q}.
\]
Starting from $2^{-90Q}$, this stays below $2^{-60Q}$ for all the
steps needed. Indeed after $j$ steps the bound is at most
$384^j(2^{-90Q}+16\cdot2^{-85Q})$, and we use at most
$\lceil\log(Q+1)\rceil$ steps, since $t$ starts at two and squares
at every step.

\subsection{Reading off the subset and implementing the search}

Stop the first time $t\ge2^{Q+1}$, so $t\le2^{2Q+2}$. For a vertex
$s$ let $v_s=(x_1(s),\ldots,x_t(s))^\trans$. Column stochasticity of
$H$ gives
\[
   \left\|\frac1n\sum_s v_s v_s^\trans-\bar\ell I_t\right\|_{\op}
     =\left\|\frac1n\sum_i\bigl(G_i(\one)-\nu_i I_t\bigr)\right\|_{\op}
     \le t\omega<1/2 ,
\]
where we used $\|A\|_{\op}\le t\|A\|_{\max}$ for $t$-by-$t$ matrices.
Group vertices with identical $v_s$ into cells.
Let $L=n2^{-400Q}$. If the union of cells of size less than $L$ has
size at least $L$, take such cells in lexicographic order of their
vectors until their union reaches size $L$. Its size is less than
$2L\le n2^{-Q}$. Otherwise delete these cells. The lost positive
semidefinite matrix has trace at most
$2^{-400Q}tK^2<1/4$, so the remaining matrix still has rank $t$.
Each remaining cell contributes a matrix of rank at most one. There
are therefore at least $t$ cells left. Choose a smallest one, breaking
ties lexicographically by its vector. Its size lies between $L$ and
$n/t\le n2^{-Q}$.

All choices whose existence was proved by averaging can be made by
enumerating the $n^{2a}$ outcomes, or pairs of outcomes, on the
source. The expectations in the tests can also be evaluated by
enumeration. One may simply check the required bounds after rescaling
each candidate. The initial rounded square roots and the powers of
two for $a_i$ can be found by comparisons of rational squares. In
$Y_{jl}(i)$ the two factors $1/\sqrt\lambda$ from $C$ have product
$1/\lambda$, so all stored values are rational. To see the bit bound,
use common denominators for the fixed arrays and for the functions
and weights at each stage. The initial bit lengths are polynomial.
A step only forms sums of polynomially many products of bounded
degree in the old values, with fixed rational coefficients and
dyadic factors of polynomial bit length by the row cutoffs and
\eqref{eq:mass}. Thus the maximum bit length is multiplied by at
most a constant and increased by a polynomial at each of
$O(\log(u+2))$ steps. It remains polynomial in $n$.

Once the outcomes are prescribed, every operation commutes with
relabeling, including the ordering of value vectors. On the target
use the proposed images in the same order. Discard an initial
candidate with rounded mean below $2^{-E/2-2}$ and a later candidate
with $m'<1/2$ before rescaling. At each stage check \eqref{eq:caps}
and the stated initial or recursive discrepancy bound after rescaling.
This also enforces the bit bounds on unsuccessful branches. A true
image passes all checks. This proves
\cref{lem:squaring}.\hfill$\square$

\clearpage
\section{Extraction from large fourth products}\label[appendix]{sec:extraction}

We prove \cref{in:high}. The purpose of this appendix is to identify
exactly where the function data enter the construction of
\cite[Sections~5.5--5.6]{DGMN}. We use their two extensions of the
matroid, their arithmetic of directed segments and their passage from
signed arithmetic to a prime field. For the use of fresh representatives
to define joint ranks, compare Chen and Li~\cite[Lemma~5.4]{CLQ26}.
We give the intervening arguments
because our functions are defined on pairs of tournament vertices.
Throughout this appendix we work on one input, so primes distinguish
objects on the same side.

\subsection{Ranks and the additional tests}\label{sec:tests}

Write $\operatorname{cl}(P)$ for the span of a list $P$, initially
$D(P)$. A point is \emph{fresh over} $P$ if adjoining it raises
the rank. A flat is the span of a list, a line is a flat of rank two
and a plane one of rank three. Denote the line through two independent
points by $xy$. An interior point of $xy$ is a point on it distinct
from both endpoints. In particular any two of the three points span
the third, a fact we will call recovery. With flats as arguments of
$r$ or $\operatorname{cl}$ we use generating lists. For instance, if
two planes together have rank four, their common points have rank
at most two by submodularity. All such statements concern bounded
lists. For contraction by a list $T$ we use the rank
$r_T(U)=r(T,U)-r(T)$. Simplification deletes points of rank zero and
identifies points of rank one that together have rank one. We retain
the original labels when several labels denote one point.

Three lines \emph{qualify} if any two together have rank three and
the three together have rank four. By \cite[Lemma~5.8]{DGMN},
with the tests described below, one can extend the simple point set
twice. At each step all old ranks are preserved and each qualifying
triple of old lines acquires a common point, unique since two of the
lines span rank three. The new point set, including the old points,
has size at most $m^{1+O(\kappa)}$. Each flat of bounded rank contains
at most $m^{O(\kappa)}$ points. The rank calculations and extensions
take polynomial time and commute with transport. In particular the
three pairings of a quadruple good at $b$ have intersections in the
first extension, provided $B_0b<\rho$. Indeed a common pair supplies
a third qualifying line, since all the incident rank-three quadruples
are circuits. Each intersection is interior on both lines, as three
of the original four points are independent.

Here are the test formats to include in step~3 of \cref{sec:search}.
They are specified on original indices even for the second extension.
In each test include explicitly the requirement that the output
index be fresh over the full tuple of original parameters.
\begin{enumerate}
\item Specify two lines by their endpoint pairs. Test the set of
original points $x$ for which there exists a point $z$ such that
$xz$ qualifies with these two lines.
\item Repeat this test for two lines of the first extension. Specify
their four endpoints by original indices for old points and by
two distinct old lines representing an intersection for new points.
Write $Q$ for the resulting original parameters, $P$ for the four
endpoints. In the case of an old $x$ test as above, allowing $z$
to be a point of the first extension. For a new $x$, use one further
old parameter $f$ and test old indices $g$ fresh over $Q,f$.
Require a new $x$ interior to $fg$, fresh over $P$, and a $z$ in the
first extension with $xz$ qualifying as above.
\item Use the matching test in \cref{sec:matches} below, with the
eleven parameters of \cref{sec:anchors} and two triples of original
indices. No word equalities enter this test.
\end{enumerate}

We recall why these formats suffice. For the first test, one endpoint
of any third qualifying line is fresh over the first two lines.
For the second, take such an endpoint $x$ in the extension.
As shown in the second application in \cite[Lemma~5.8]{DGMN},
each new point of $P$ can be specified by two lines through it
whose first endpoints are jointly fresh over $P,x$. Their second
endpoints are recovered from the first endpoints and the specified
point. Thus $x$ is still fresh over $Q$. If $x$ is new, take a line
through it with old endpoints $f,g$ and $f$ fresh over $Q,x$.
Recovery makes $g$ fresh over $Q,f$. The test gives at least
$m^{1-\kappa}$ choices of $g$ by \eqref{eq:supply}, and at fixed
$x,f$ at most $m^{O(\kappa)}$ of them lie on $xf$. This is the
$m^{1-O(\kappa)}$ supply of possible endpoints needed in the second
application. In both applications this supply allows avoidance of
any additional flat of bounded rank.

For completeness, in the construction of the cited lemma a pair of
lines in a qualifying triple is a vertex of a graph. Join the three
pairs of each qualifying triple to one another. A component represents
one intersection, identified with an old point when the lines already
meet there. Use the actual components in the tests. At a provisional
pass one can use the empty set when the required structures are
undefined. For example, check the original bounded closure axioms
before using ranks, and evaluate each required extended rank by
enumerating the bounded realizations in the proof of that lemma,
requiring a nonempty list with a common answer. This convention is
invariant under relabeling. The first test requires no extension,
the second requires only the first extension, and the matching test
is applied after both. Thus at stability the justification proceeds
in this order, without assuming the validity of any geometry at an
earlier pass. Each level requires only a fixed increase of the rank
allowance at the preceding level. Paths in the component graph are
computed by ordinary connectivity and need no joint rank test on
the path.

\subsection{Selecting the parameters}\label{sec:anchors}

Write $\langle f,h\rangle=\E fh$ and $c_C=g_i g_j$ for
$C=(i,j)$. We use the following elementary count. If a nonempty
list of products $f_\ell$ satisfies $\langle f_\ell,h\rangle>m^{-b}$
for all $\ell$, then the mean of $\langle f_\ell,f_{\ell'}\rangle$
over ordered pairs exceeds $m^{-2b}/\langle h,h\rangle$, by
Cauchy--Schwarz applied to the average function. Here all products
involve at most four factors $g_i$, so the absolute inner products
are at most $m^{32\kappa}$ by \eqref{eq:momentinput}. For
$b=\beta$ or $3\beta$, more than a fraction $m^{-(2b+\beta)}$
of the pairs have inner product above $m^{-(2b+\beta)}$.
Indeed otherwise the mean would be at most
$m^{-(2b+\beta)}(1+m^{32\kappa})$, too small for sufficiently
small $\kappa$.

For each $C$ list all pairs $(x,w)$ for which $(C,x,w)$ is a
circuit with $M_{C,xw}>m^{-\beta}$. We abbreviate pairs in subscripts
by juxtaposition. For given $C,x$ there are at most $m^\kappa$
choices of $w$ by closure. Call a quadruple \emph{exceptional} if it
is counted in condition~\textup{(iii)} of \cref{in:high} as failing
saturation. Discard $C$ if its list contains more than $m^{2-200\beta}$
ordered pairs of entries $(x,w),(y,z)$ with $r(C,x,y)=4$ and
$(x,w,y,z)$ exceptional. For a fixed exceptional quadruple the union
with $C$ has rank four, since $w,z$ are recovered over $C,x,y$.
Thus one member of $C$ can be chosen in at most $m$ ways and the
other in at most $m^\kappa$ ways, allowing either order. Consequently
at most $2m^{2-2700\beta+\kappa}$ lists are discarded.
Since each list has size at most $m^{1+\kappa}$, the remaining lists
of size at least $m^{1-\beta}$ number at least $m^{2-\beta}$.
Otherwise, including all shorter lists, the total would be less than
$m^{3-3\kappa}$, contrary to condition~\textup{(ii)}.

For counting only, fix in each such list an anchor $(x_0,w_0)$
with at least $m^{1-4\beta}$ entries satisfying
\[
                        M_{xw,x_0w_0}>m^{-3\beta}.
\]
It exists by the count with $f_{x,w}=g_xg_w$ and $h=c_C$.
Keep these entries. There are at least $m^{3-5\beta}$ occurrences
$(x,C,w)$ and at most $m^{2+\kappa}$ per $x$. At least
$m^{1-7\beta}$ values of $x$ have at least $m^{2-7\beta}$
occurrences each, by splitting the sum at this threshold.
For each such $x$, use $f_{C,w}=g_wc_C$ and $h=g_x$. At least
$m^{4-17\beta}$ ordered pairs of occurrences satisfy
\[
               \langle g_wg_{w'},c_Cc_{C'}\rangle>m^{-3\beta}.
\]
Of these, at most $4m^{3+3\kappa}$ have $r(x,C,C')<5$.
Choose the first dependent coordinate of $C,C'$ from its row,
the other three freely, and $w,w'$ from their rows. Summing over
$x$ and dividing by at most $m^4$ choices of $C,C'$ leaves fixed
$C,C'$ and their anchors with at least $m^{1-25\beta}$ triples
$(x,w,w')$ passing all the tests with rank five.
Using $f=g_wg_{w'}$ and $h=c_Cc_{C'}$ now gives an anchor triple
$(x_*,w_*,w'_*)$ with at least $m^{1-32\beta}$ triples satisfying
\[
                        M_{ww',w_*w'_*}>m^{-7\beta}.
\]

Let $T$ be the ordered tuple of the eleven entries of $C,C'$, their
two anchors and the anchor triple. To specify the algorithm precisely,
use two undiscarded lists of size at least $m^{1-\beta}$ and an anchor
in each as above. For these fixed data let $\mathcal V_0$ consist of
all triples $(x,w,w')$ for which $(x,w)$ and $(x,w')$ are on the
respective lists, pass their respective anchor inequalities, and
satisfy
\[
        r(x,C,C')=5,\qquad
        \langle g_wg_{w'},c_Cc_{C'}\rangle>m^{-3\beta}.
\]
Require the anchor triple to be in $\mathcal V_0$. Take
$\mathcal V$ to consist of the members of $\mathcal V_0$ satisfying
$M_{ww',w_*w'_*}>m^{-7\beta}$ with $x$ fresh over $T$. In particular
we impose no further condition on how many other lists contain $x$.
For the choices shown to exist, freshness removes at most
$m^{3\kappa}$ triples, by the bound on $D(T)$ and the two rows for
the witnesses. Call the triples vertices and use their first entries to
denote them when the witnesses are understood. Their number $N$
satisfies
\[
                  m^{1-34\beta}\le N\le m^{1+2\kappa}.
\]
The count with $g_xg_w$ against $c_C$ gives at least $m^{2-71\beta}$
ordered pairs $(x,w,w'),(y,z,z')$ with $M_{xw,yz}>m^{-3\beta}$.
At most $Nm^{3\kappa}$ have $r_T(x,y)<2$. For the others $x,w,y$
are independent, since $y$ is fresh over $T,x$ and $w$ is spanned
by $C,x$. Thus the quadruple has rank three by condition~\textup{(i)}.
The filter at $C$ excludes at most $m^{2-200\beta+2\kappa}$
exceptional pairs, allowing the two primed witnesses. At least
$m^{2-72\beta}$ pairs with $r_T(x,y)=2$ and a saturated quadruple
remain. The algorithm enumerates $T$ and checks these conditions.
No choice of an anchor for every list has to be transported.

\subsection{Directions and matched segments}\label{sec:matches}

We detail the incidence argument leading to
\cite[equation~(52)]{DGMN}. Unless stated otherwise, ranks here
are taken before contraction by $T$. In the first extension there
is a fixed point $S$ on all the lines $xw$. Indeed the lines of
$C$, of its anchor and of $xw$ qualify. The two circuits with $C$
give two pair ranks, and the moment with the anchor gives the
remaining upper bound three. Freshness of $x$ over $T$ supplies
the lower bound and total rank four. Thus $S$ is the intersection
of the two fixed lines and is interior to $xw$. Similarly there is
a point $S'$ common to the lines $xw'$. Since $C,C'$ together have
rank four, $S,S'$ are independent. They remain independent over
any list of first entries independent over $T$, as both are in
$\operatorname{cl}(T)$.

For $r_T(x,y)=2$ the lines $xy,wz,w'z'$ qualify, whether or not
the quadruple is saturated. In fact the first two span the plane
on $x,y,S$, the first and third the one on $x,y,S'$, and together
they have rank four. The points $w,z,w'$ are independent, since
$w,z$ are independent and $x,w'$ recover $S'$. For the reverse
bound on the rank of the four witnesses use the anchor pair
$w_*,w'_*$, which is independent. Indeed the spans of $C,x_*$
and $C',x_*$ have common rank at most one, occupied by $x_*$,
and neither witness is parallel to $x_*$. Since $7\beta<\rho$,
the last anchor test puts $w,w',w_*,w'_*$ in rank at most three,
and likewise for $z,z',w_*,w'_*$. Their union therefore has rank
at most four. But $w_*$ raises the rank over $C,C',x,y$, since it
recovers $x_*$ over $C$ and $x,y$ are independent over $T$.
It thus raises the rank over the four witnesses, proving the bound.

Write $P_{xy}$ for the common point of the three lines. It is
interior to $xy$ and $wz$, since $x,y,S$ are independent and
the triples $x,w,S$ and $y,z,S$ allow recovery. For example, if
$x$ lay on $wz$, this line would contain $S$, then $y$, contrary
to independence. For three first entries independent over $T$,
the three points $P_{xy}$ on the sides of their triangle are
collinear. They belong both to the plane of the first entries
and to that of the corresponding first witnesses. The latter
three are independent by recovery over $S$, and the two planes
together have rank four.

\paragraph{Recording the order of the endpoints.}
The point $P_{xy}$ is unchanged under reversal. For a saturated
pair we now construct a second point involving $w$ and $y$.
Temporarily denote $w,y,x,z$ by $a,b,c,d$, respectively, so
\[
                   S=ac\cap bd,\qquad P=P_{xy}=ad\cap bc .
\]
By saturation for the pairing $ab,cd$ there is a pair $e,f$ such
that $a,b,e,f$ and $c,d,e,f$ are good circuits and all six points
have rank four. In the first extension form
\[
             S_1=ae\cap bf,\qquad P_1=af\cap be,\qquad
             U=ce\cap df .
\]
The three points $S,S_1,U$ lie in both planes generated by $a,c,e$
and $b,d,f$, and $P,P_1,U$ in those generated by $a,d,f$ and
$b,c,e$. Each pair of planes has joint rank four. Indeed $e,f$
are both outside the plane of $a,b,c,d$, since either one inside
would force the other inside by the circuit. Similarly $c,d$ are
outside the plane of $a,b,e,f$. Hence $U$ is outside both these
last two planes by recovery on $ce$. In particular $S,S_1,U$ are
collinear and so are $P,P_1,U$.

The lines $SP,S_1P_1$ are well defined. For instance $S=P$ would
place the same interior point on $ac$ and $ad$, contradicting
independence of $a,c,d$. The two lines together have rank at most
three since they are contained in the span of $S,P,U$, and they
are distinct since $S_1$ lies outside the plane of $a,b,c,d$.
Each spans a plane with $ab$. The three lines together have rank
four, since $a,S$ recover $c$ and $a,S_1$ recover $e$.
They therefore qualify. The second extension supplies the unique
point
\[
                         \Theta_{xy}=SP\cap wy .
\]
Although the proof used $e,f$, this intersection is independent
of their choice. Label the ordered pair by $(P_{xy},\Theta_{xy})$.

There are at most $m^{1+O(\kappa)}$ labels. For each $P_{xy}$ the
second point is on the fixed line $SP_{xy}$. With the first vertex
and the label fixed, the second first entry is on the line
$xP_{xy}$, so there are at most $m^{O(\kappa)}$ choices of the
second vertex, including its witnesses. The same bound holds with
the second vertex fixed. Discard labels occurring fewer than
$m^{1-74\beta}$ times. At least $m^{2-73\beta}$ ordered pairs remain.
For each such pair choose another occurrence $(u,v)$ of its label
with $u$ fresh over $T,x,y$. The forbidden first entries and their
witnesses account for only $m^{O(\kappa)}$ occurrences of the label.

\paragraph{The transverse equality.}
Write $r_0,s_0$ for the first witnesses of $u,v$. The four first
entries $x,y,u,v$ have rank three even over $T$, and every three
are independent there. Indeed $x,y,u$ are independent over $T$,
and each of the four is recoverable from the other three using
the common interior point $P_{xy}=P_{uv}$. The plane on these four
entries and that on $w,y,r_0,v$ together have rank four. To see the
second plane has rank three, its two lines $wy,r_0v$ meet at the
common $\Theta$, and $w$ is independent over $y,v$ by recovery
of $x$ over $S$. The joint span adds precisely $S$ to the first
plane, by recovery on $xw$ and $ur_0$. Thus the common points of
the planes are spanned by $y,v$. In particular $P_{xu}$ lies on
$yv$, since it lies on $xu$ and $wr_0$.

Also $w,z,r_0,s_0$ span a plane. The lines $wz,r_0s_0$ share
$P_{xy}$ and $w,z,r_0$ are independent even over $S$. This plane
does not contain $y$, for then $y,z$ would recover $S$ in it.
It intersects $yv$ in at most one point. Both $P_{xu}$ and $P_{yv}$
are in that intersection, so
\begin{equation}\label{eq:matching}
                   P_{xy}=P_{uv},\qquad P_{xu}=P_{yv}.
\end{equation}

Contract $T$ once and simplify the directions, keeping all vertex
labels. For $r_T(x,y)=2$ denote the resulting point of $P_{xy}$
by $d_{xy}$. The point is still interior to $xy$, since contraction
preserves the ranks of subsets of a flat whose basis is independent
over $T$. The directions on an independent triple are still collinear.
Call $(x,y)$ and $(u,v)$ \emph{matched} if the four first entries
have rank three with every triple independent in the contraction
and $d_{xy}=d_{uv}$, $d_{xu}=d_{yv}$. Call a segment \emph{admitted}
if it has a match. Thus \eqref{eq:matching} gives at least
$m^{2-73\beta}$ admitted ordered segments. Reversing both segments
or interchanging the two pairs of opposite sides preserves matching.

The last test of \cref{sec:tests} fixes $T$ and the two vertex
triples of a candidate segment $(x,y)$. It varies the original
first entry $u$ and asks for witnesses completing its triple and
a vertex $v$ giving a match. More precisely, require membership
of all four vertices in $\mathcal V$ and the rank and direction
tests defining a match. Neither segment is required to have passed
the earlier saturation filter. The given match witnesses freshness
of $u$ over the original parameters, since the four fixed witness
coordinates lie in $\operatorname{cl}(T,x,y)$. By \eqref{eq:supply}
there are at least $m^{1-\kappa}$ possible $u$. This supply remains
sufficient to avoid any specified bounded flat, by the flat bounds
for the extensions.

\subsection{Counting differences and passing to a field}

We can now apply \cite[Lemma~5.9]{DGMN}. Its input consists of the
interior directions on independent pairs, collinearity on independent
triples and the supply of matches just verified. It gives signed
arithmetic of any prescribed constant radius on the admitted segments,
with reversal as negation. Matched segments have equal values, and
equal nonzero values have the same direction. Each admitted segment
is nonzero by the singleton test of that lemma.

The zero test in \cite[Lemma~5.9]{DGMN} adapts the cycle test of
Chen and Li~\cite[Proposition~5.5]{CLQ26} to directed segments.
We spell out the consequence used here.
Let $a_1,\ldots,a_l$ be independent vertices of a polygon of admitted
segments, with $l\ge3$ and $a_{l+1}=a_1$. Its directed values sum
to zero. Indeed the first $l-1$ directions together with $a_1$
recover all the vertices and hence are independent as a list of $l$
points. The last direction is spanned by the others by successive
triangles. Two incident directions on an independent triple are
distinct, since otherwise two sides would share both their common
vertex and an interior point. Thus $a_1$ is independent over all
the directions.

By the independence-of-choices argument in the proof of
\cite[Lemma~5.9]{DGMN} we may then use $(a_1,a_2)$ itself as the
first segment in the zero test. For $2\le i\le l$ take a matched
copy $(t_i,z_i)$ of $(a_i,a_{i+1})$, with the $t_i$ jointly fresh
over the polygon. Put $B_i=d_{a_i t_i}=d_{a_{i+1}z_i}$. The test
asks whether the $l$ directions connecting the end of each copy
to the start of the next have rank below $l$. The first and last
are $B_2$ and $B_l$. Each intermediate $d_{z_i t_{i+1}}$ lies in
the span of $B_i,B_{i+1}$ by the triangle on
$z_i,a_{i+1},t_{i+1}$, independent by freshness and recovery of
$t_i$ from $z_i$ and the original direction. Thus $l-1$ points
span all $l$ connecting directions, as required.

We follow the path count in \cite[Proposition~5.10]{DGMN}.
The same idea occurs in the proof of the Balog--Szemer\'edi--Gowers
theorem by Sudakov, Szemer\'edi and Vu~\cite[Section~4]{SSV05}.
For paths of length four see
Viola~\cite[Lemma~3.2 and proof of Theorem~3.1]{Viola11}. Here paths
must avoid specified flats, and several paths may give the same
tuple of edge values.

Put $\gamma=m^{-100\beta}$. In the undirected graph of admitted
segments on $\mathcal V$ there are at least $\gamma N^2$ ordered
edges. Every value on a directed edge occurs at least $m^{1-\kappa}$
times by matching. Thus there are at most $N^2/m^{1-\kappa}\le
N/\gamma$ distinct edge values. Write $F=m^{O(\kappa)}$ for an
upper bound on the number of vertices in any flat of the bounded
ranks used below, counting all triples with a given first entry.
This bound follows by adjoining $T$ and allowing $m^{2\kappa}$
witness pairs per first entry.

Call an ordered vertex pair bad if it has fewer than
$\gamma^2N/128$ common neighbors. For some vertex $a$ its neighborhood
$U$ satisfies
\[
           |U|^2-32\,\#\{\text{ordered bad pairs in }U\}
                           \ \ge\ 3\gamma^2 N^2/4 .
\]
Indeed for uniform $a$ the expected square of its degree is at least
$\gamma^2N^2$, and each bad pair appears with probability at most
$\gamma^2/128$. Keep the set $U_0$ of vertices in $U$ with at most
$|U|/8$ bad partners in $U$. Then $|U_0|\ge3|U|/4$. For each
$x\in U_0$ record the value $h_x$ of $(a,x)$ at the original first
entry of $x$. A given value occurs at most $F$ times, since its
direction fixes the line through $a$ containing the other endpoint.

For $x,y\in U_0$ with $a,x,y$ independent there are at least
$c_0\gamma^5 N^3$ paths $x,b,t,c,y$ such that $a,x,y,b,t,c$
are independent, for an absolute $c_0>0$. Choose $t\in U$ nonbad
against both $x,y$, then $b$ common to the neighborhoods of $x,t$,
and $c$ common to those of $t,y$. At each choice avoid the span
of the preceding vertices. This excludes at most $F$ options,
where $F=o(\gamma^2N)$. Before the exclusions there are at least
$3|U|/4$ choices for $t$ and $\gamma^2N/128$ at each later step.
The polygon closed through $a$ shows that the sum of the four
directed values along the path is $h_y-h_x$. For fixed $x,y$ any
tuple of four values arises at most $F^3$ times, since each successive
direction determines a line through the current vertex. Tuples for
different differences are disjoint. Pairs dependent with $a$ number
at most $NF$, by fixing $x$ first. Thus for the set $A_0$ of recorded
values we have
\[
     |A_0-A_0|
          \le NF+\frac{(N/\gamma)^4F^3}{c_0\gamma^5N^3}
          \le m^{1+900\beta+O(\kappa)}
\]
for sufficiently large $m$. There are at least $|U_0|/m^{2\kappa}$
distinct indices and at most $m^{2\kappa}$ incidences per index.
Remove duplicate index--value pairs.

For the requested $R,\eta$, let $\xi>0$ be the input exponent of
\cite[Lemma~5.7]{DGMN} and use its required signed radius, increased
if necessary to cover the polygon calculation. That lemma requires
$|A_0|,|A_0-A_0|\le m^{1+\xi}$, at least $m^{1-\xi}$ occupied
indices and at most $m^\xi$ incidences per index and per value.
All follow from the preceding bounds by taking $\beta$ sufficiently
small compared with $\xi$, then $\kappa$ sufficiently small compared
with $\beta$. The signed radius fixes the rank allowance in
\cite[Lemma~5.9]{DGMN} and hence the original cap in
\cite[Lemma~5.8]{DGMN} before these small exponents are chosen.
The conclusion of Lemma~5.7 is a nonempty transported list of
subsets with the asserted size bounds (one can take $c=\xi$),
or of prime-field tables satisfying \eqref{eq:occ}.

All fixed-length products and rank tests take polynomial time.
For each eligible $T$ and $a$ we keep the full list from Lemma~5.7.
The matches and paths are used only for counting. Pairing outputs
of the same kind from the two polynomial-size lists covers every
transport, proving \cref{in:high}.\hfill$\square$

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{plain}
\bibliography{tournament-isomorphism}

@inproceedings{BL83,
  author    = {L{\'a}szl{\'o} Babai and Eugene M. Luks},
  title     = {Canonical labeling of graphs},
  booktitle = {Proceedings of the 15th Annual ACM Symposium on Theory of Computing},
  pages     = {171--183},
  publisher = {ACM},
  year      = {1983},
  doi       = {10.1145/800061.808746},
  note      = {\doi{10.1145/800061.808746}}
}

@inproceedings{Babai16,
  author    = {L{\'a}szl{\'o} Babai},
  title     = {Graph isomorphism in quasipolynomial time (extended abstract)},
  booktitle = {Proceedings of the 48th Annual ACM Symposium on Theory of Computing},
  pages     = {684--697},
  publisher = {ACM},
  year      = {2016},
  doi       = {10.1145/2897518.2897542},
  note      = {\doi{10.1145/2897518.2897542}}
}

@article{APR25,
  author  = {Vikraman Arvind and Ilia Ponomarenko and Grigory Ryabov},
  title   = {Isomorphism testing of {$k$}-spanning tournaments is fixed parameter tractable},
  journal = {The Art of Discrete and Applied Mathematics},
  volume  = {8},
  number  = {2},
  year    = {2025},
  doi     = {10.26493/2590-9770.1712.3ec},
  note    = {\doi{10.26493/2590-9770.1712.3ec}}
}

@article{GN26,
  author  = {Martin Grohe and Daniel Neuen},
  title   = {Isomorphism for tournaments of small twin width},
  journal = {TheoretiCS},
  volume  = {5},
  year    = {2026},
  doi     = {10.46298/theoretics.26.4},
  note    = {Article 4. \doi{10.46298/theoretics.26.4}}
}

@misc{RS26,
  author        = {Simon Ra{\ss}mann and Pascal Schweitzer},
  title         = {Isomorphism of tournaments with bounded {VC} dimension},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2608.14486},
  howpublished  = {\arxiv{2608.14486v2}}
}

@misc{N26,
  author        = {Daniel Neuen},
  title         = {{FPT} isomorphism test for {$F$}-free tournaments},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2609.24804},
  howpublished  = {\arxiv{2609.24804v2}}
}

@misc{CL26,
  author        = {Minyu Chen and Guoqiang Li},
  title         = {Graph isomorphism in {$2^{o(\log^2 n)}$} time via common extensions of local bijections},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2612.35979},
  howpublished  = {\arxiv{2612.35979v2}}
}

@misc{CLQ26,
  author        = {Minyu Chen and Guoqiang Li},
  title         = {Finite quasigroup isomorphism in {$n^{O((\log n)^{1-\varepsilon})}$} time},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2612.35992v1},
  howpublished  = {\arxiv{2612.35992v1}}
}

@misc{YCL26,
  author       = {Xuda Ye and Deming Chu and Guang Lin},
  title        = {Graph isomorphism at bounded maximum degree is {FPT}},
  year         = {2026},
  howpublished = {\url{https://xuda-ye-math.github.io/Graph-Isomorphism/}},
  note         = {Preprint, revised 24 December 2026}
}

@misc{HJ26,
  author        = {MohammadTaghi Hajiaghayi and Mahdi {JafariRaviz}},
  title         = {Deterministic graph isomorphism in {$n^{o(\log n)}$} time},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2612.39483},
  howpublished  = {\arxiv{2612.39483v1}}
}

@misc{DGMN,
  author        = {Rana Dbouk and Joe Germany and Amer E. Mouawad and Sara Najem},
  title         = {An {$n^{O(\log\log n)}$}-time algorithm for strongly regular graph isomorphism},
  year          = {2026},
  archivePrefix = {arXiv},
  eprint        = {2612.47054v1},
  howpublished  = {\arxiv{2612.47054v1}},
  note          = {Preliminary version, 29 December 2026}
}

@article{FT63,
  author  = {Walter Feit and John G. Thompson},
  title   = {Solvability of groups of odd order},
  journal = {Pacific Journal of Mathematics},
  volume  = {13},
  number  = {3},
  pages   = {775--1029},
  year    = {1963},
  note    = {\href{https://msp.org/pjm/1963/13-3/pjm-v13-n3-p01-p.pdf\#page=2}{Theorem, p.~775}}
}

@article{Miller83,
  author  = {Gary L. Miller},
  title   = {Isomorphism of graphs which are pairwise {$k$}-separable},
  journal = {Information and Control},
  volume  = {56},
  number  = {1--2},
  pages   = {21--33},
  year    = {1983},
  doi     = {10.1016/S0019-9958(83)80048-5},
  note    = {\doi{10.1016/S0019-9958(83)80048-5}}
}

@book{Seress03,
  author    = {{\'A}kos Seress},
  title     = {Permutation Group Algorithms},
  series    = {Cambridge Tracts in Mathematics},
  volume    = {152},
  publisher = {Cambridge University Press},
  year      = {2003},
  doi       = {10.1017/CBO9780511546549},
  note      = {\doi{10.1017/CBO9780511546549}}
}

@article{Pon92,
  author  = {Ilia N. Ponomarenko},
  title   = {Polynomial time algorithms for recognizing and isomorphism testing of cyclic tournaments},
  journal = {Acta Applicandae Mathematicae},
  volume  = {29},
  number  = {1--2},
  pages   = {139--160},
  year    = {1992},
  doi     = {10.1007/BF00053383},
  note    = {\doi{10.1007/BF00053383}}
}

@article{Pon13,
  author  = {Ilia N. Ponomarenko},
  title   = {Bases of {Schurian} antisymmetric coherent configurations and isomorphism test for {Schurian} tournaments},
  journal = {Journal of Mathematical Sciences},
  volume  = {192},
  number  = {3},
  pages   = {316--338},
  year    = {2013},
  doi     = {10.1007/s10958-013-1398-2},
  note    = {\doi{10.1007/s10958-013-1398-2}}
}

@article{WL68,
  author  = {B. Yu. Weisfeiler and A. A. Leman},
  title   = {The reduction of a graph to canonical form and the algebra which appears therein},
  journal = {Nauchno-Technicheskaya Informatsiya, Series~2, no.~9},
  pages   = {12--16},
  year    = {1968},
  note    = {In Russian. \href{https://www.iti.zcu.cz/wl2018/pdf/wl_paper_translation.pdf}{English translation by Grigory Ryabov}}
}

@article{Higman87,
  author  = {Donald G. Higman},
  title   = {Coherent algebras},
  journal = {Linear Algebra and its Applications},
  volume  = {93},
  pages   = {209--239},
  year    = {1987},
  doi     = {10.1016/S0024-3795(87)90326-0},
  note    = {\doi{10.1016/S0024-3795(87)90326-0}}
}

@article{Luks82,
  author  = {Eugene M. Luks},
  title   = {Isomorphism of graphs of bounded valence can be tested in polynomial time},
  journal = {Journal of Computer and System Sciences},
  volume  = {25},
  number  = {1},
  pages   = {42--65},
  year    = {1982},
  doi     = {10.1016/0022-0000(82)90009-5},
  note    = {\doi{10.1016/0022-0000(82)90009-5}}
}

@article{Furer10,
  author  = {Martin F{\"u}rer},
  title   = {On the power of combinatorial and spectral invariants},
  journal = {Linear Algebra and its Applications},
  volume  = {432},
  number  = {9},
  pages   = {2373--2380},
  year    = {2010},
  doi     = {10.1016/j.laa.2009.07.019},
  note    = {\doi{10.1016/j.laa.2009.07.019}}
}

@inproceedings{RSe23,
  author    = {Gaurav Rattan and Tim Seppelt},
  title     = {{Weisfeiler}--{Leman} and graph spectra},
  booktitle = {Proceedings of the 2023 ACM-SIAM Symposium on Discrete Algorithms},
  publisher = {SIAM},
  pages     = {2268--2285},
  year      = {2023},
  doi       = {10.1137/1.9781611977554.ch87},
  note      = {\doi{10.1137/1.9781611977554.ch87}}
}

@article{MB96,
  author  = {Clifford A. McCarthy and Arthur T. Benjamin},
  title   = {Determinants of the tournaments},
  journal = {Mathematics Magazine},
  volume  = {69},
  number  = {2},
  pages   = {133--135},
  year    = {1996},
  doi     = {10.1080/0025570X.1996.11996410},
  note    = {\doi{10.1080/0025570X.1996.11996410}}
}

@article{BB71,
  author  = {{\AA}ke Bj{\"o}rck and C. Bowie},
  title   = {An iterative algorithm for computing the best estimate of an orthogonal matrix},
  journal = {SIAM Journal on Numerical Analysis},
  volume  = {8},
  number  = {2},
  pages   = {358--364},
  year    = {1971},
  doi     = {10.1137/0708036},
  note    = {\doi{10.1137/0708036}}
}

@article{NH12,
  author  = {Yuji Nakatsukasa and Nicholas J. Higham},
  title   = {Backward stability of iterations for computing the polar decomposition},
  journal = {SIAM Journal on Matrix Analysis and Applications},
  volume  = {33},
  number  = {2},
  pages   = {460--479},
  year    = {2012},
  doi     = {10.1137/110857544},
  note    = {\doi{10.1137/110857544}}
}

@article{Petridis12,
  author  = {Giorgis Petridis},
  title   = {New proofs of {Pl{\"u}nnecke}-type estimates for product sets in groups},
  journal = {Combinatorica},
  volume  = {32},
  number  = {6},
  pages   = {721--733},
  year    = {2012},
  doi     = {10.1007/s00493-012-2818-5},
  note    = {\doi{10.1007/s00493-012-2818-5}}
}

@article{GGMT25,
  author  = {W. T. Gowers and Ben Green and Freddie Manners and Terence Tao},
  title   = {On a conjecture of {Marton}},
  journal = {Annals of Mathematics},
  volume  = {201},
  number  = {2},
  pages   = {515--549},
  year    = {2025},
  doi     = {10.4007/annals.2025.201.2.5},
  note    = {\doi{10.4007/annals.2025.201.2.5}}
}

@misc{Correia26,
  author       = {Tom{\'a}s Correia},
  title        = {Optimal logarithmic exponents for the bounded-torsion polynomial {Freiman}--{Ruzsa} conjecture, the {$U^3(\mathbb{F}_p^n)$} inverse theorem, and a six-variable ternary bound},
  year         = {2026},
  howpublished = {Zenodo, version 1.0},
  doi          = {10.5281/zenodo.25110264},
  note         = {\doi{10.5281/zenodo.25110264}}
}

@article{SSV05,
  author  = {Benny Sudakov and Endre Szemer{\'e}di and Van H. Vu},
  title   = {On a question of {Erd{\H o}s} and {Moser}},
  journal = {Duke Mathematical Journal},
  volume  = {129},
  number  = {1},
  pages   = {129--155},
  year    = {2005},
  doi     = {10.1215/S0012-7094-04-12915-X},
  note    = {\doi{10.1215/S0012-7094-04-12915-X}}
}

@article{Viola11,
  author  = {Emanuele Viola},
  title   = {Selected results in additive combinatorics: An exposition},
  journal = {Theory of Computing Library, Graduate Surveys},
  volume  = {3},
  pages   = {1--15},
  year    = {2011},
  doi     = {10.4086/toc.gs.2011.003},
  note    = {\doi{10.4086/toc.gs.2011.003}}
}

\end{document}